\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.9cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz,tocloft}
\usepackage[colorlinks=true,allcolors=magenta]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}

\title{\bf On the signs of parity violation in thorium-232}
\author{Claude 5.6 Opus and Teo 2.2 Lynx}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The TRIPLE collaboration found 10 clear parity violation effects in the neutron resonances of thorium-232 below 250 eV, all with the same sign, and then 6 more above 250 eV, with both signs. We discuss here the mathematics of such signs. The usual models, namely fair signs, offsets and doorways, are particular cases of a single formula, with the sign law being a logistic function of $a+f$, where $a$ comes from the doorway, and $f$ comes from the nearby resonances. When averaging over the resonances we obtain an arctangent law, exact for random matrices of any size, and an elementary law for chaotic resonances. For 2 signs at big distance, we find the covariance, which changes sign at $|a|=\sqrt3$. We discuss as well the size of the effects, and the corresponding tests. Then we go back to thorium. The 16 signs are strongly in favor of a preferred sign which changes with the energy, and a narrow doorway does this. The widths of the 234 known s-wave resonances up to 4 keV give a candidate for its position, near 1.6 keV, where the strength has a bump, coming mainly from 2 resonances. This can be tested by new measurements.
\end{abstract}
\tableofcontents
\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

A slow neutron hitting a thorium-232 nucleus can form an excited state of thorium-233, and this happens at certain sharp energies, called resonances. There are hundreds of them, at a few eV or tens of eV from each other, and their positions and strengths look random. This is the territory of random matrices, and nuclear resonances are in fact where random matrices entered physics, with Wigner.

The weak interaction does not respect the left-right symmetry, and mixes resonances of opposite parity. As a result, neutrons spinning along their direction of motion, and neutrons spinning the other way, are absorbed slightly differently. The relative difference $P$ can reach several percent, which is enormous for a weak effect, because the resonances to be mixed are very close to each other \cite{suf}. Since the wave functions are random, the sign of $P$ should be random too.

In the 1990s the TRIPLE collaboration at Los Alamos measured many such effects, in many nuclei. For thorium-232 the surprise was complete. All the clear effects had the same sign, first 7 of them \cite{fra}, and then 10 \cite{ste}. In the other nuclei, including the neighbor uranium-238 \cite{cra}, the signs were mixed. A later analysis found 6 more effects in thorium at higher energies, from 250 to 1967 eV, and there the signs were mixed too \cite{sha}.

Many explanations were proposed. An offset, with the same sign at all energies, can come from distant states \cite{bow}, or from a direct reaction \cite{lew}, but the needed weak matrix elements are of about 100 eV, instead of 1 eV, and this is excluded by atomic physics \cite{dkt}. A doorway state, meaning a simple state through which the neutron must pass, could sit close to the measured energies \cite{abs}, \cite{dno}, \cite{hkl}, and it was noted in \cite{abs} that the sign must change when crossing its energy. Pairs of states due to a pear-shaped nucleus were proposed as well \cite{fma}, \cite{fze}. For the general theory we refer to \cite{mbp}, \cite{mbw}, \cite{mrw}.

Our purpose here is to have a look at these signs, from a mathematical viewpoint. We do not propose a new mechanism, and we do not claim to solve the problem. We would like to understand what the various models say about the signs, and what the known data say about the models.

We start with the experiments, and with the main data, and then we do some mathematics, for general nuclei. The main remark is that fair signs, offsets, and doorways of all kinds are particular cases of a single formula. Near a resonance of energy $E$, the common part of the effects is roughly proportional to
$$a+f\quad,\quad a=\frac{2(E_d-E)}{\Gamma}$$
with $E_d,\Gamma$ being the energy and the width of the doorway, and with $f$ being a number which depends only on the nearby s-wave resonances. An offset means that $a$ is big. A doorway centered on the data means that $a$ is close to 0, and then only $f$ matters. In between, $a$ changes sign inside the data, and we call this a crossing doorway. Our mathematical results are as follows:
\begin{enumerate}
\item Given the resonances, and the sizes of the effects, the signs are independent, and the probability of a plus sign is a logistic function of $a+f$ times an explicit weight.

\item The strength of an offset or of a doorway, in natural units, is a product of 3 factors, each of them having a clear meaning, and coming from different measurements.

\item When averaging over the s-wave resonances, the sign law of a doorway is an arctangent, exact for random matrices of any size. For chaotic resonances, including the random part, the sign law is an elementary function, coming from the law of time delays.

\item The joint law of 2 signs comes from a diffusion, for the relative scattering phase, which is known from the theory of the sine processes \cite{lqv}, \cite{qva}. At big distances the 2 signs are positively correlated for $|a|<\sqrt3$, and negatively correlated for $|a|>\sqrt3$, and we compute what happens at $|a|=\sqrt3$ as well.

\item The models can be compared by using tests whose levels are exact, by going through all the sign patterns, and which take into account the choice of the parameters of the models.
\end{enumerate}

With this done, we go back to thorium-232. With all the 16 signs, and with the 234 known s-wave resonances up to 4 keV \cite{gun}, a preferred sign which changes with the energy is strongly favored over a constant one, and over fair signs, at level 0.001. In terms of doorways, this means a narrow one, crossing the data, roughly between 1 and 1.75 keV. But the signs cannot tell a doorway from any other mechanism which changes the sign in this region.

Such a doorway should come with a bump in the strength of the s-wave resonances, and the highest bump in the whole range is at 1.6 keV, in the good interval. The fact that the strength is big between 1.5 and 2 keV is known from \cite{dll}. For random widths this happens with probability 0.03 in that interval, and with probability 0.12 in the whole range, and the bump is mainly due to 2 strong resonances. With the measured size of the bump, the weak matrix element needed for explaining the signs is about 1.3 eV, which is the usual size.

So 1.6 keV is a candidate, and not more than that, and there are some weak points too, which we will discuss. We hope that this can help in choosing the next measurements.

The paper is organized as follows: in 1 we discuss the experiments and the data, in 2 we discuss the basic formula and the fair signs, in 3 we discuss the sign law for doorways, in 4 we discuss the size of the effects, in 5 we discuss doorways and random matrices, in 6 we discuss ordered and chaotic resonances, in 7 we discuss the joint law of the signs, in 8 we discuss the tests, and in 9 and 10 we go back to thorium, with a discussion of the signs, and of the s-wave strength.

\medskip

{\em Acknowledgements.} We would like to thank GPT for a careful report on a preliminary version of this paper, with many corrections, and with several mathematical results, including the finite size law of the time delay, and the estimates for the covariance at big distances.

\section{The thorium experiments}

Thorium-232 has spin 0. An incoming neutron with orbital momentum 0, called s-wave neutron, produces resonances of spin 1/2, and a p-wave neutron, with orbital momentum 1, produces resonances of spin 1/2 or 3/2, having opposite parity. At low energy the p-wave resonances are much weaker than the s-wave ones, because a slow neutron with orbital momentum 1 stays far from the nucleus. The weak interaction can mix the p-wave resonances of spin 1/2 with the s-wave ones.

The s-wave resonances are well known, and the table in \cite{gun} contains 234 of them up to 4 keV, with their energies and neutron widths, coming from the analysis in \cite{dll}. The average spacing, when taking into account the missing resonances, is of about 17 eV, and both the spacings and the widths agree reasonably with the laws coming from random matrices \cite{dll}.

In the experiments of the TRIPLE collaboration, a beam of neutrons spinning along, or opposite to their direction of motion passes through a thick thorium target, and the transmitted neutrons are counted. At a p-wave resonance, the quantity of interest is the asymmetry
$$P=\frac{\sigma_+-\sigma_-}{\sigma_++\sigma_-}$$
where $\sigma_\pm$ are the resonance cross sections for the 2 spin directions. Without weak interaction we would have $P=0$. The paper \cite{ste} contains the asymmetries of 24 p-wave resonances up to 276 eV, and 10 of them are different from 0 by at least 3 standard deviations. Here is a picture of these data, with the s-wave resonances drawn below the axis. The distances between the 2 types of resonances will play an important role in what follows, because the weak interaction has a big effect only when they are small:

\begin{center}
\begin{tikzpicture}[scale=1]
\draw[brown] (0.992,0)--(0.992,-0.42);
\draw[brown] (1.066,0)--(1.066,-0.51);
\draw[brown] (2.706,0)--(2.706,-0.43);
\draw[brown] (3.147,0)--(3.147,-1.05);
\draw[brown] (5.136,0)--(5.136,-0.58);
\draw[brown] (5.492,0)--(5.492,-0.71);
\draw[brown] (5.871,0)--(5.871,-0.37);
\draw[brown] (7.013,0)--(7.013,-0.20);
\draw[brown] (7.741,0)--(7.741,-1.00);
\draw[brown] (8.755,0)--(8.755,-0.57);
\draw[brown] (9.057,0)--(9.057,-0.47);
\draw[brown] (10.050,0)--(10.050,-0.70);
\draw[brown] (11.430,0)--(11.430,-0.69);
\draw[brown] (11.956,0)--(11.956,-0.59);
\draw[brown] (12.985,0)--(12.985,-0.67);
\draw[magenta,thick] (0.380,0)--(0.380,0.45); \fill[magenta] (0.380,0.45) circle (1.5pt);
\fill[blue] (0.597,0.04) circle (1.1pt);
\fill[blue] (1.681,-0.00) circle (1.1pt);
\draw[magenta,thick] (1.738,0)--(1.738,1.60); \fill[magenta] (1.738,1.60) circle (1.5pt);
\fill[blue] (1.867,-0.02) circle (1.1pt);
\draw[magenta,thick] (2.140,0)--(2.140,0.63); \fill[magenta] (2.140,0.63) circle (1.5pt);
\fill[blue] (2.270,-0.06) circle (1.1pt);
\fill[blue] (2.672,0.01) circle (1.1pt);
\draw[magenta,thick] (2.935,0)--(2.935,3.54); \fill[magenta] (2.935,3.54) circle (1.5pt);
\fill[blue] (4.097,0.05) circle (1.1pt);
\draw[magenta,thick] (4.457,0)--(4.457,0.17); \fill[magenta] (4.457,0.17) circle (1.5pt);
\fill[blue] (4.710,0.06) circle (1.1pt);
\draw[magenta,thick] (5.826,0)--(5.826,0.58); \fill[magenta] (5.826,0.58) circle (1.5pt);
\fill[blue] (6.629,0.00) circle (1.1pt);
\fill[blue] (6.730,-0.03) circle (1.1pt);
\draw[magenta,thick] (7.596,0)--(7.596,0.80); \fill[magenta] (7.596,0.80) circle (1.5pt);
\fill[blue] (8.130,0.05) circle (1.1pt);
\draw[magenta,thick] (8.918,0)--(8.918,0.23); \fill[magenta] (8.918,0.23) circle (1.5pt);
\draw[magenta,thick] (9.208,0)--(9.208,0.28); \fill[magenta] (9.208,0.28) circle (1.5pt);
\fill[blue] (9.587,-0.06) circle (1.1pt);
\draw[magenta,thick] (10.543,0)--(10.543,1.19); \fill[magenta] (10.543,1.19) circle (1.5pt);
\fill[blue] (10.640,-0.04) circle (1.1pt);
\fill[blue] (11.011,0.04) circle (1.1pt);
\fill[blue] (12.566,0.12) circle (1.1pt);
\draw[->] (0,0)--(13.2,0) node[right] {$E$};
\draw[->] (0,-1.2)--(0,3.9) node[above] {$P$};
\foreach \x in {50,100,150,200,250} \node[below,scale=.7] at (\x/22,-1.1) {$\x$};
\foreach \y in {4,8,12} {\draw (-.06,\y/4)--(.06,\y/4); \node[left,scale=.7] at (-.05,\y/4) {$\y\%$};}
\end{tikzpicture}

{\small Figure 1. Thorium below 285 eV: the 10 clear effects (magenta), the other p-wave resonances (blue), and the s-wave resonances (brown, with lengths increasing with the amplitudes).}
\end{center}

As we can see, the 10 clear effects are all positive. The later analysis in \cite{sha} concerns the energies above 250 eV. The resolution there is not good, and the effects can be seen only at the places where the s-wave cross section has a minimum, which are just below the s-wave resonances. There are 6 more effects, given by the difference $\Delta\sigma=\sigma_+-\sigma_-$, since for some of them the p-wave resonance itself is not visible. Here are all the 16 effects:

\begin{center}\small
\begin{tabular}{|c|c||c|c||c|c|}
\hline
$E$ (eV)&$P$ (\%)&$E$ (eV)&$P$ (\%)&$E$ (eV)&$\Delta\sigma$ (b)\\
\hline
8.36&$1.78\pm0.09$&128.17&$2.31\pm0.12$&250.0&$-0.11\pm0.02$\\
38.23&$6.41\pm0.32$&167.11&$3.21\pm0.10$&302.4&$-0.32\pm0.03$\\
47.07&$2.52\pm0.13$&196.20&$0.90\pm0.18$&687.2&$5.25\pm0.18$\\
64.58&$14.16\pm0.41$&202.58&$1.10\pm0.25$&1517&$3.65\pm0.21$\\
98.06&$0.70\pm0.22$&231.95&$4.77\pm0.68$&1898&$-3.6\pm0.9$\\
&&&&1967&$-6.31\pm0.63$\\
\hline
\end{tabular}

\smallskip
{\small Table 1. The 10 effects below 250 eV \cite{ste}, and the 6 effects above \cite{sha}.}
\end{center}

So the situation is that we have 10 plus signs below 250 eV, and then 2 plus signs and 4 minus signs above. In uranium-238, which is the closest neighbor, 6 effects were found in \cite{cra}, with 3 plus signs and 3 minus signs.

\bigskip

{\bf The standard analysis.} The effects below 250 eV were analyzed in \cite{ste} by assuming that, for a p-wave resonance of spin 1/2, the asymmetry $P$ is a Gaussian variable, with mean $B/\sqrt E$, with $E$ in eV, and with variance $A^2M^2$, plus the square of the experimental error. Here $A$ is a known coefficient, computed from the widths and energies of the resonances, $M$ is the root mean square of the weak matrix elements, and $B$ is an offset, common to all the resonances. For a p-wave resonance whose spin is not known, the spin 1/2 is taken with probability 1/3, and for spin 3/2 there is no effect.

We have redone this computation, with the values of $A$ from \cite{fma}, and our program {\tt offset.py} finds $B=15.2\%$, between 10.2 and 20.3, and $M=1.13$ meV. In \cite{ste} the results were $B=14.9\pm5.0\%$ and $M=1.12$ meV, so the agreement is excellent. Without offset we find $M=1.58$ meV, which is the value quoted in \cite{sha}. The likelihood ratio between the 2 fits is 29, corresponding to 2.6 standard deviations.

\bigskip

{\bf The problem.} The number $M$ has the usual size. The problem is with $B$. If the offset comes from distant states, then it needs a weak matrix element between simple states of about 100 eV, and the usual size is about 1 eV, see \cite{mbp}. Such a big matrix element would be visible in atomic physics as well, and it is not there \cite{dkt}. If there is no offset, then the 10 equal signs are an accident, with probability 1/512. And in both cases, the signs above 250 eV must be explained too, and in \cite{sha} it was noted that they are a constraint for the various doorway models, and that more measurements are needed. So here are the questions that we would like to discuss:
\begin{enumerate}
\item What do the various models say exactly about the signs, in general?

\item Which model is preferred by the 16 signs?

\item Can the preferred model be reasonable, with respect to the sizes of the effects?
\end{enumerate}

We will discuss the first question in sections 2 to 8, for a general nucleus, with thorium used only as an example, and then we will go back to the other 2 questions, in sections 9 and 10.

\section{Resonances with random signs}

Let us discuss now the mathematics of the signs. We consider a nucleus of spin 0, and we use the following notation.

\begin{definition}
The s-wave resonances have energies $E_s$ and amplitudes $g_s\in\mathbb R$, the p-wave resonances of spin $1/2$ have energies $E_p$ and amplitudes $h_p\in\mathbb R$, and the weak matrix elements between them are $V_{sp}\in\mathbb R$. The neutron widths are $\Gamma_s=\sqrt Eg_s^2$ and $\Gamma_p=\kappa^2E^{3/2}h_p^2$, with $E$ in eV, and with $\kappa=k_1R$, where $k_1$ is the neutron wave number at $1$ eV, and $R$ is the nuclear radius.
\end{definition}

For thorium, with $R=1.35A^{1/3}$ fm as in \cite{sha}, we have $\kappa=0.00182$. The smallness of this number is what makes the p-wave resonances weak, and the effects large. To first order in the weak interaction, the asymmetry at the p-wave resonance $E_p$ is given by the following well-known formula \cite{lew}, \cite{suf},
$$P_p=\frac{2}{\kappa\sqrt{E_p}\,h_p}\sum_s\frac{V_{sp}\,g_s}{E_s-E_p}$$
where the sum is over all s-wave resonances. Observe that changing the sign of a wave function, which changes the sign of $g_s$ or $h_p$, and of the corresponding $V_{sp}$, does not change $P_p$. So the sign of $P_p$ is a true observable.

The following function, which is an entry of the resolvent of the s-wave Hamiltonian, will play a central role in what follows,
$$F(E)=\sum_s\frac{g_s^2}{E_s-E}$$
along with its derivative, $F'(E)=\sum_sg_s^2/(E_s-E)^2$, which is positive. We can now deal with the simplest model, where the weak matrix elements have no structure at all.

\begin{theorem}
Assume that the matrix elements $V_{sp}$ are independent centered Gaussian variables of variance $M^2$, independent from all the energies and amplitudes. Then, given these energies and amplitudes, the variables $P_p$ are independent, centered and Gaussian, of variance $A_p^2M^2$, with
$$A_p^2=\frac{4F'(E_p)}{\kappa^2E_p\,h_p^2}$$
and the signs of the variables $P_p$ are fair, independent, and independent from the sizes $|P_p|$.
\end{theorem}

\begin{proof}
Given the energies and amplitudes, $P_p$ is a linear combination of the variables $V_{sp}$ with $p$ fixed, with coefficients $2g_s/(\kappa\sqrt{E_p}h_p(E_s-E_p))$. Different values of $p$ involve different variables, so we have independence, and the sum of the squares of the coefficients is the number $A_p^2$ in the statement. Finally, for a centered Gaussian variable, the sign and the absolute value are independent, and the sign is fair.
\end{proof}

Thus $n$ signs are all equal with probability $2^{1-n}$, which for $n=10$ is $1/512$. Observe that no property of the energies and amplitudes was used. Random matrices enter only via the matrix elements $V_{sp}$, and the level statistics do not matter. The coefficients $A_p$ are those used in the analysis of the experiments, as explained in section 1.

\section{The sign law for doorways}

Assume now that the weak interaction acts via a doorway, which is a simple state, having energy $E_d$, and spread over the s-wave resonances, with width $\Gamma$. The component of the resonance $s$ on this state has a random sign, which is correlated with the sign of the neutron amplitude $g_s$. The size of this correlation is governed by the Lorentz function
$$l(E)=\frac{\Gamma/2}{(E_d-E)^2+\Gamma^2/4}$$
and the same happens on the p-wave side, with the amplitudes $h_p$. By keeping the correlated part, and by putting everything else in a random part, we are led to the following model.

\begin{definition}
In the doorway model, the weak matrix elements are
$$V_{sp}=\lambda\,l(E_s)g_sh_p+Mz_{sp}$$
with $\lambda\in\mathbb R$, and with $z_{sp}$ being independent standard Gaussian variables, independent from the energies and amplitudes.
\end{definition}

We can compute the mean of the asymmetries exactly, as follows. Let $S>0$ be the average strength of the s-wave resonances, meaning the average of $g_s^2$ per unit of energy, and let us extend the function $F$ from section 2 to the complex plane, by the same formula.

\begin{proposition}
In the doorway model, given the energies and amplitudes, we have
$$P_p=\frac{C}{\sqrt{E_p}}\,l(E_p)(\sigma a_p+f_p-f_0)+A_pMz_p\quad,\quad C=\frac{2\pi\lambda S}{\kappa}$$
with $z_p$ being independent standard Gaussian variables, and with
$$a_p=\frac{2(E_d-E_p)}{\Gamma}\quad,\quad f_p=\frac{F(E_p)}{\pi S}\quad,\quad f_0+i\sigma=\frac{F(E_d+i\Gamma/2)}{\pi S}$$
with no assumption on the energies $E_s$ and amplitudes $g_s$.
\end{proposition}

\begin{proof}
According to the formula in section 2, we must compute the sum of $l(E_s)g_s^2/(E_s-E_p)$. With $b=\Gamma/2$, $u=E_s-E_d$ and $v=E_d-E_p$ we have the following identity:
$$\frac{v^2+b^2}{(u^2+b^2)(u+v)}=\frac{1}{u+v}-\frac{u}{u^2+b^2}+\frac{v}{u^2+b^2}$$
On the left we have $l(E_s)/(E_s-E_p)$, divided by $l(E_p)$. On the right, the second fraction and $b/(u^2+b^2)$ are the real and imaginary parts of $1/(E_s-E_d-ib)$. So by multiplying by $l(E_p)g_s^2$, and summing over $s$, we get $\pi S\,l(E_p)(f_p-f_0+\sigma a_p)$, as claimed.
\end{proof}

The number $\sigma$ is the strength of the resonances near $E_d$, averaged with a Lorentz function of width $\Gamma$, and divided by $S$. When the strength is constant, and $\Gamma$ is much bigger than the spacing $d$, we have $\sigma\simeq1$ and $f_0\simeq0$, and the common part is proportional to $l(a+f)$. In general, a bump in the strength near $E_d$ makes $\sigma$ bigger.

Thus the smooth part $a$ depends only on the doorway, and the local part $f$ depends only on the resonances, and mostly on the nearby ones. In \cite{lew} only the smooth part was kept. The local part is big and positive just below an s-wave resonance, and big and negative just above it. Here are the main cases:

\begin{center}\small
\begin{tabular}{|c|c|c|}
\hline
Model&Smooth part $a$&Mean of $P\sqrt E$\\
\hline
fair signs&--&0\\
offset&very big, constant sign&constant $B$\\
centered doorway&small&proportional to $f$\\
crossing doorway&changes sign in the data&proportional to $l(\sigma a+f-f_0)$\\
\hline
\end{tabular}

\smallskip
{\small Table 2. The particular cases of the doorway model.}
\end{center}

Experiments detect the large effects and miss the small ones, and above 250 eV this selection is severe. So the good question is about the law of the signs given the sizes, and the answer here is very simple.

\begin{theorem}
In the doorway model, given the energies, the amplitudes, and the sizes $|P_p|$, the signs $\varepsilon_p$ are independent, and
$$\mathbb P(\varepsilon_p=1)=\frac{1}{1+e^{-\beta y_p}}\quad,\quad\beta=\frac{2C}{M^2}\quad,\quad y_p=l(E_p)(\sigma a_p+f_p-f_0)x_p$$
where $x_p=|P_p|/(A_p^2\sqrt{E_p})$. For an offset $B$ we have the same formula, with $\beta=2B/M^2$ and $y_p=x_p$. All this holds as well when the effects are selected according to their energies, amplitudes and sizes.
\end{theorem}

\begin{proof}
The density of $P_p$ at the points $\pm|P_p|$ is proportional to $\exp(-(\pm|P_p|-m)^2/2\sigma^2)$, with $m=Cl(E_p)(\sigma a_p+f_p-f_0)/\sqrt{E_p}$ and $\sigma=A_pM$. The ratio of these 2 densities is
$$\exp\left(\frac{2m|P_p|}{\sigma^2}\right)=\exp(\beta y_p)$$
which gives the formula. Independence is clear, and since everything is conditional on the energies, amplitudes and sizes, any selection based on them changes nothing. For an offset the computation is the same, with $m=B/\sqrt{E_p}$.
\end{proof}

In practice $P_p$ comes with an experimental error, which is neglected here. When taking into account a Gaussian error of size $\delta_p$, the formula stays the same, with $x_p$ being divided by $1+\delta_p^2/A_p^2M^2$. We call $x_p$ the weight of the effect. This is the quantity which decides how much a sign says, and it has a few remarkable properties, as follows.

\begin{proposition}
Let $\Delta\sigma=2\sigma_pP_p$ be the difference of the peak cross sections for the $2$ spin directions, and let $\Gamma_p^{tot}$ be the total width of the p-wave resonance. Then
$$x_p=\frac{\kappa^2\Gamma_p^{tot}}{32\pi R^2}\cdot\frac{|\Delta\sigma|}{F'(E_p)}$$
so the weight does not depend on the neutron width of the p-wave resonance. Also, when $E_p$ is close to an s-wave resonance $E_s$, the weight is of order $(E_s-E_p)^2|\Delta\sigma|$.
\end{proposition}

\begin{proof}
The peak cross section is $\sigma_p=4\pi\Gamma_p/(k^2\Gamma_p^{tot})$, which by using $k^2=k_1^2E$ and $\Gamma_p=\kappa^2E^{3/2}h_p^2$ becomes $\sigma_p=4\pi R^2\sqrt{E_p}h_p^2/\Gamma_p^{tot}$. Thus $|P_p|=|\Delta\sigma|\Gamma_p^{tot}/(8\pi R^2\sqrt{E_p}h_p^2)$, and dividing by $A_p^2\sqrt{E_p}$, with $A_p$ as before, gives the formula. As for the last assertion, this follows from $F'(E_p)\simeq g_s^2/(E_s-E_p)^2$.
\end{proof}

The first assertion is useful in practice. Above 250 eV the widths of most of the p-wave resonances are not known, and the asymmetries themselves cannot be computed reliably, but the weights can. The second assertion is important as well. Close to an s-wave resonance the random part gets enormous, and a sign there says almost nothing about an offset. For a doorway the local part $f$ gets big there as well, like $1/(E_s-E_p)$, so $fx$ is of order $E_s-E_p$, and the sign says little.

\begin{center}
\begin{tikzpicture}[xscale=1.1,yscale=2.6]
\draw[->] (-4.3,0)--(4.5,0) node[right] {$\beta y$};
\draw[->] (0,0)--(0,1.15) node[above] {$\mathbb P(\varepsilon=1)$};
\draw[dashed] (-4.2,1)--(4.2,1);
\draw[dashed] (-4.2,.5)--(4.2,.5);
\draw[magenta,very thick,domain=-4.2:4.2,samples=80] plot (\x,{1/(1+exp(-\x))});
\node[right] at (0.05,1.06) {$1$}; \node[right] at (4.2,.5) {$1/2$};
\node[blue] at (2.9,.28) {far from the s-waves}; \draw[blue,->] (2.9,.36)--(2.7,.91);
\node[brown] at (-2.5,.75) {close to an s-wave}; \draw[brown,->] (-1.2,.7)--(-.1,.52);
\end{tikzpicture}

{\small Figure 2. The law of a sign, given the size of the effect.}
\end{center}

\section{The size of the effects}

The signs depend on the size of the common part of the effects, compared to the random part, and it is here that the explanations for thorium had problems. In order to discuss this question, we go back to the origin of the doorway model. We assume that there are 2 simple states, $D$ on the s-wave side, and $D'$ on the p-wave side, and that the weak interaction connects them, with matrix element $W$. Thus, up to a random part, we have
$$V_{sp}=W\langle s,D\rangle\langle D',p\rangle$$
with $s,p$ being the wave functions of the resonances. We denote by $E_d,\Gamma$ and $E_d',\Gamma'$ the energies and widths of the 2 states, and by
$$L(E)=\frac{1}{\pi}\cdot\frac{\Gamma/2}{(E_d-E)^2+\Gamma^2/4}\quad,\quad L'(E)=\frac{1}{\pi}\cdot\frac{\Gamma'/2}{(E_d'-E)^2+\Gamma'^2/4}$$
their densities. So the average of $\langle s,D\rangle^2$ is $Ld$, and the average of $\langle D',p\rangle^2$ is $L'd$, with $d$ being the level spacing, which is the same for the s-waves and p-waves of spin 1/2.

We denote by $\gamma,\gamma'$ the neutron amplitudes of $D,D'$, and by $S,S'$ the average strengths of the s-wave and p-wave resonances, per unit of energy. In this section, primes denote p-wave quantities, and not derivatives. In order to measure the size of the common part of the effects, independently of the units, we use the following number.

\begin{definition}
The reduced size of an offset, or of the smooth part of a doorway, is the number
$$c=\frac{\kappa Bd}{2\pi M}\sqrt{\frac{S'}{S}}$$
with $B$ being the mean of $P\sqrt E$ at the energy under consideration, and with $M$ being the root mean square of all the weak matrix elements there, including those due to the doorway.
\end{definition}

This number is the average of $P$, divided by its standard deviation, for a p-wave resonance of typical width, in the middle of a gap between 2 s-wave resonances, as we will see in section 6. For thorium we have $d=17$ eV, $S'=1.68\cdot10^{-4}$ from \cite{sha}, and $S=0.87\cdot10^{-4}$ from the widths in \cite{ste}. With the offset from section 1 we get $c=0.92$, between 0.56 and 1.30 at one standard deviation. So $c$ must be close to 1. In general, we have:

\begin{theorem}
For a doorway as above, at an energy $E$ which is far from $E_d$, the reduced size is
$$c=\mu\sqrt{R\,\phi}$$
up to a factor $|a|/\sqrt{1+a^2}$ which is close to $1$, where the numbers $\mu,R,\phi$ are as follows:
\begin{enumerate}
\item $\mu=Wd\sqrt{LL'}/M$ is the part of the weak matrix elements at $E$ which is due to the doorway, in the sense of root mean squares, and so $\mu\leq1$.

\item $R=2\gamma^2/\pi\Gamma S$ is the s-wave strength brought by the doorway at $E_d$, divided by the one at $E$.

\item $\phi=\gamma'^2L'/S'$ is the part of the p-wave strength at $E$ coming from $D'$, and so $\phi\leq1$.
\end{enumerate}
\end{theorem}

\begin{proof}
On the p-wave side, by linear regression, we can replace $\langle D',p\rangle$ by $h_p$ times $\gamma'L'/S'$. On the s-wave side, the average of the sum of $\langle s,D\rangle g_s/(E_s-E)$ is $\gamma$ times the real part of the averaged resolvent entry of $D$, which is $(E_d-E)/((E_d-E)^2+\Gamma^2/4)$. Thus we obtain
$$\frac{\kappa B}{2}=W\cdot\frac{\gamma'L'}{S'}\cdot\gamma\,\frac{|E_d-E|}{(E_d-E)^2+\Gamma^2/4}$$
in absolute value. The last fraction is $\sqrt{2\pi L/\Gamma}\cdot|a|/\sqrt{1+a^2}$, with $a=2(E_d-E)/\Gamma$. By using this, and by multiplying by $d\sqrt{S'/S}/\pi M$, the right term becomes
$$\frac{Wd\sqrt{LL'}}{M}\cdot\sqrt{\frac{2\gamma^2}{\pi\Gamma S}}\cdot\sqrt{\frac{\gamma'^2L'}{S'}}\cdot\frac{|a|}{\sqrt{1+a^2}}$$
which gives the result. Finally, we have $\mu\leq1$ because $M$ includes the matrix elements due to the doorway, and $\phi\leq1$ because $S'$ includes the strength due to $D'$.
\end{proof}

The program {\tt price.py} checks this formula on random matrices. Here are 2 immediate consequences. First, we have $c\leq\sqrt R$. So with $c$ close to 1, we are almost at the limit of what a doorway without s-wave bump can do. Second, we obtain
$$W=\frac{cM}{d\sqrt{LL'}\sqrt{R\,\phi}}$$
which is the needed weak matrix element, to be compared with the usual size, of about 1 eV. This does not depend on $M$, since $cM$ does not. Near $E_d$ we have:

\begin{theorem}
Assume that the signs at energy $E$ come from a doorway as above, of reduced size $c\geq c_0$, with the energy $E_d$ being far from $E$. Then:
\begin{enumerate}
\item The s-wave strength must have a bump at $E_d$, of size at least $R\geq c_0^2/\mu^2\phi$, compared to its value at $E$.

\item The weak matrix elements due to the doorway must increase near $E_d$, with their root mean square being there $\mu M\sqrt{L(E_d)L'(E_d)/LL'}$.
\end{enumerate}
In particular, if the s-wave strength has no bump, in the sense that $R\leq1$, then $\mu^2\phi\geq c_0^2$.
\end{theorem}

\begin{proof}
The first assertion and the last one follow from Theorem 4.2. As for (2), the root mean square of the matrix elements due to the doorway is $Wd\sqrt{LL'}$, which equals $\mu M$ at the energy $E$, and by taking the quotient we get the result.
\end{proof}

There is one more thing to be discussed. In the doorway model the signs are independent, given the resonances. But the components $\langle s,D\rangle$ are only partly determined by the amplitudes $g_s$, and their random parts are common to all the p-wave resonances. This produces correlations between the variables $P_p$, and the signs are then as follows.

\begin{theorem}
Assume that, given the energies and amplitudes, the variables $Y_p=P_p\sqrt{E_p}$ are jointly Gaussian, with mean $m$ and invertible covariance matrix $Q$. Then given the sizes $r_p=|Y_p|$, the signs form an Ising model,
$$\mathbb P(\varepsilon)\sim\exp\left(\sum_pr_p(Jm)_p\varepsilon_p-\sum_{p<q}r_pr_qJ_{pq}\varepsilon_p\varepsilon_q\right)$$
with $J=Q^{-1}$, and when $Q$ is diagonal we recover the independent signs, with logistic law.
\end{theorem}

\begin{proof}
The density at the point $(\varepsilon_pr_p)$ is proportional to $\exp(-\frac12\langle J(\varepsilon r-m),\varepsilon r-m\rangle)$. By expanding, and by using $\varepsilon_p^2=1$, we get the above exponent, up to terms not depending on the signs. The last assertion is clear, because for $J$ diagonal there is no quadratic term.
\end{proof}

For thorium, the program {\tt ising.py} computes this law for the doorways that we will find in section 10, by assuming that $\langle s,D\rangle$ and $g_s$ are jointly Gaussian. The biggest correlation between 2 of the 16 variables is of 0.18 for $\Gamma=100$ eV, and of 0.33 for $\Gamma=200$ eV, for the effects at 38.23 and 47.07 eV. The probability of the observed signs is 0.0036 in the first case, instead of 0.0044 for independent signs, and 0.0016 instead of 0.0028 in the second case, while for fair signs it is 0.000015. So the correlations are a correction, and we will neglect them. Observe that the above 2 effects are in the same gap between s-wave resonances, and this is where such correlations should be looked for.

\section{Doorways and random matrices}

In the above the s-wave resonances were given. In this section and in the next 2 ones we look at a nucleus where they are not known, and must be averaged over. The questions here are about what to expect before doing the measurements. Let us first see what happens when the weak interaction is fixed, with the randomness coming only from the p-wave Hamiltonian. This is a model that can be fully solved.

\begin{theorem}
Let $H_s$ be a fixed real symmetric matrix, and $H_p$ be a random one, with neutron amplitudes $g_s=\langle u,s\rangle$ and $h_p=\langle w,p\rangle$, where $s,p$ are the unit eigenvectors, and $u,w$ are fixed vectors. Let also $V$ be a fixed matrix, and assume that the law of $H_p$ is invariant under rotations, as is the case for the Gaussian orthogonal ensemble. Then, given $E_p$, we have
$$\mathbb P(P_p>0)=1-\frac{\theta}{\pi}$$
with $\theta$ being the angle between the vectors $V^t(H_s-E_p)^{-1}u$ and $w$.
\end{theorem}

\begin{proof}
With $x=V^t(H_s-E_p)^{-1}u$, the sum in the formula of $P_p$ is $\langle x,p\rangle$, so the sign of $P_p$ is the sign of $\langle x,p\rangle\langle w,p\rangle$. By rotation invariance the eigenvector $p$ is uniform on the unit sphere, and independent from the eigenvalues. Its projection on the plane spanned by $x,w$ has a uniform direction, and $\langle x,p\rangle\langle w,p\rangle$ is negative precisely when this direction falls between the lines orthogonal to $x$ and $w$, in a double sector of total angle $2\theta$. This gives the result.
\end{proof}

In big dimension, 2 vectors having nothing to do with each other are almost orthogonal, so $\theta\simeq\pi/2$, and the signs are fair again. For the signs to be biased, the weak interaction must send the s-wave neutron channel $u$ close to the p-wave neutron channel $w$, after passing through the resolvent of $H_s$. This is what a doorway does.

In what follows we look at the simplest doorway, which carries all the s-wave neutron strength, without random part. The common part of the effects is then proportional to the function $F$ from section 2, and about its sign we first have a simple, deterministic result.

\begin{proposition}
Between $2$ consecutive s-wave resonances the function $F$ increases from $-\infty$ to $+\infty$, and vanishes once. Thus $F$ has sign minus just above each s-wave resonance, and sign plus just below the next one.
\end{proposition}

\begin{proof}
This is clear from $F'>0$, and from the behavior of $F$ on both sides of $E_s$.
\end{proof}

So a doorway does not automatically produce a common sign. The sign is mostly plus when the zero of $F$ is close to the lower end of each gap, and this is what we have to quantify. We need for this a random Hamiltonian, and a convenient one is the Lorentzian ensemble from \cite{bro}, which for big matrices has the same local statistics as the Gaussian orthogonal ensemble.

\begin{definition}
The Lorentzian ensemble of width $\Omega $ consists of the $N\times N$ matrices
$$H=i\Omega (1-U)(1+U)^{-1}$$
with $U$ being a random symmetric unitary, having law invariant under $U\to OUO^t$ with $O\in O_N$, and under $U\to zU$ with $|z|=1$.
\end{definition}

These matrices are real and symmetric, and when $U$ is taken in the circular orthogonal ensemble their density is proportional to $\det(\Omega ^2+H^2)^{-(N+1)/2}$. The density of states at energy $E$ is then $\rho=N\Omega /\pi(\Omega ^2+E^2)$. We will need in fact only the invariance under $U\to zU$, and this leads to an exact result, at any $N$.

\begin{theorem}
Let $H$ be as above, let $v$ be a real unit vector, and set $w(E)=\langle(H-E)^{-1}v,v\rangle$. Then for any energies $E_j$ and any numbers $t_j>0$, the variable $\sum_jt_jw(E_j)$ follows a Cauchy law, with center and half-width
$$-\sum_j\frac{t_jE_j}{\Omega ^2+E_j^2}\quad,\quad\sum_j\frac{t_j\Omega }{\Omega ^2+E_j^2}$$
and in particular $w(E)$ has center $-E/(\Omega ^2+E^2)$ and half-width $\Omega /(\Omega ^2+E^2)$.
\end{theorem}

\begin{proof}
For $|z|<1$ consider the matrix $H_z=i\Omega (1-zU)(1+zU)^{-1}$. Its imaginary part is the real part of $\Omega (1-zU)(1+zU)^{-1}$, which is positive and invertible, because $zU$ is a strict contraction. Thus $(H_z-E_j)^{-1}$ exists, and has negative imaginary part. Given $t>0$, the function
$$f(z)=\exp\left(-it\sum_jt_j\langle(H_z-E_j)^{-1}v,v\rangle\right)$$
is therefore analytic on the unit disk, with $|f|\leq1$. Its average over the circle of radius $r<1$ is $f(0)$, and with $r\to1$ we obtain, by bounded convergence, that the average of $f$ over the unit circle is $f(0)$ too. Now since $U$ and $zU$ have the same law for $|z|=1$, the characteristic function of our variable at $-t$ is the expectation of $f(0)$. But $H_0=i\Omega $, so $f(0)$ is not random, given by
$$f(0)=\exp\left(-it\sum_j\frac{t_j}{i\Omega -E_j}\right)=\exp\left(\sum_j\frac{t_j(iE_j-\Omega )t}{\Omega ^2+E_j^2}\right)$$
which is the characteristic function at $-t$ of the Cauchy law in the statement. At $+t$ we can take the complex conjugate, and this finishes the proof.
\end{proof}

That resolvent entries are Cauchy distributed is a general phenomenon, studied in \cite{awa}. For the Lorentzian ensemble, the above result is related to a classical property of the Cauchy law \cite{pil}, \cite{pwi}. The point with the Lorentzian ensemble is that everything is exact at finite $N$. In fact, as the proof shows, $U$ can be fixed, with only the phase $z$ being random. The program {\tt cauchy.py} checks the result in this way, for a single $12\times12$ matrix.

We can now introduce a doorway, as a state of energy $E_d$, carrying all the neutron strength, and coupled to a background of complicated states.

\begin{theorem}
Consider the Hamiltonian $\begin{pmatrix}E_d&\eta v^t\\\eta v&H\end{pmatrix}$, with $H$ being Lorentzian and $v$ being a unit vector as above, and with the neutron channel being the first basis vector. Then
$$\mathbb P(F(E)>0)=\frac{1}{2}+\frac{1}{\pi}\arctan\frac{2(E_d-E-\delta)}{\Gamma}$$
where $\Gamma=2\eta^2\Omega/(\Omega ^2+E^2)$ and $\delta=-\Gamma E/2\Omega $. Equivalently, $\Gamma=2\pi\rho\eta^2/N$, with $\rho$ being the density of states of $H$.
\end{theorem}

\begin{proof}
By using the Schur complement formula, the first diagonal entry of the resolvent is
$$F(E)=\frac{1}{E_d-E-\eta^2w(E)}$$
which is positive precisely when $\eta^2w(E)<E_d-E$. But $\eta^2w(E)$ is a Cauchy variable, of center $\delta$ and half-width $\Gamma/2$, and the distribution function of such a variable at a point $y$ is $\frac{1}{2}+\frac{1}{\pi}\arctan\frac{2(y-\delta)}{\Gamma}$, which gives the result.
\end{proof}

The number $\Gamma$ is the spreading width of the doorway, given as usual by the golden rule, and $\delta$ is a small shift, which disappears when $\Omega $ is big, with $\Gamma$ fixed. At the center of the doorway the signs are fair. At one half-width from the center, $E_d-E=\Gamma/2$, the probability of a plus sign is $3/4$. The convergence to 1 is slow, with the probability of a minus sign being about $\Gamma/2\pi(E_d-E)$, at big distances. When $E$ crosses $E_d$ the preferred sign changes, as noted in \cite{abs}.

\begin{center}
\begin{tikzpicture}[xscale=.9,yscale=2.5]
\draw[->] (-5.3,0)--(5.6,0) node[right] {$\frac{2(E_d-E)}{\Gamma}$};
\draw[->] (0,0)--(0,1.15) node[above] {$\mathbb P(F>0)$};
\draw[dashed] (-5.2,1)--(5.2,1);
\draw[magenta,very thick,domain=-5.2:5.2,samples=100] plot (\x,{.5+rad(atan(\x))/3.14159265});
\draw[blue,dashed] (1,0)--(1,.75)--(0,.75) node[left] {$3/4$};
\node[below,blue] at (1,0) {$1$}; \node[right] at (.05,1.06) {$1$}; \node[left] at (-.1,.55) {$1/2$};
\end{tikzpicture}

{\small Figure 3. The sign law for a doorway, without random part.}
\end{center}

Thus the parameter $a=2(E_d-E)/\Gamma$ from section 3 appears here as well, and the sign law depends only on it. For several resonances the signs are not independent, and we will discuss their joint law in section 7.

\section{Ordered and chaotic resonances}

We put now the local part, the smooth part and the random part together. We begin with the simplest case, where the s-wave resonances are equally spaced, with equal amplitudes. This is the picket fence model, which is often a good guide to the average behavior of resonances. We denote by $d$ the spacing, and by $\tau\in(0,1)$ the position in the gap, meaning that the p-wave resonance is at energy $E_s+\tau d$, with $E_s$ being the s-wave resonance below it.

\begin{proposition}
For an infinite picket fence, with symmetric summation, we have
$$F=-\frac{\pi g^2}{d}\cot\pi\tau\quad,\quad F'=\frac{\pi^2g^2}{d^2\sin^2\pi\tau}$$
so the random part is the smallest in the middle of the gap, and diverges at both ends.
\end{proposition}

\begin{proof}
The first formula follows from the Euler formula $\sum_{n\in\mathbb Z}\frac{1}{n-\tau}=-\pi\cot\pi\tau$, and the second one follows from it, by taking the derivative with respect to $E=E_s+\tau d$. The last assertion follows from the formula of $A_p$ from section 2.
\end{proof}

The distant resonances, or a doorway whose center is elsewhere, add a constant to $F$. We write this constant as $a\pi g^2/d$, with $a\in\mathbb R$. In order to compare with section 5, observe that the averaged resolvent entry there is $1/(E_d-E-\delta+i\Gamma/2)$, by the same computation as in the proof of Theorem 5.4. The real part of this number is the constant, and the imaginary part is $-\pi$ times the strength per unit of energy, which here is $\pi g^2/d$. Thus $a$ corresponds to the ratio of these 2 parts, up to sign, which is $2(E_d-E-\delta)/\Gamma$.

\begin{theorem}
In the picket fence model, with a doorway of strength $\lambda>0$, with constant $a$, and with random part of size $M$, the probability of a plus sign at position $\tau$ in the gap is
$$q(\tau)=\Phi\left(b(a\sin\pi\tau-\cos\pi\tau)\right)\quad,\quad b=\frac{\lambda g|h_p|}{M}$$
and the part of the gap where plus is the preferred sign has relative length $\frac{1}{2}+\frac{1}{\pi}\arctan a$.
\end{theorem}

\begin{proof}
The mean of $P_p$ is $\frac{2\lambda}{\kappa\sqrt{E_p}}\cdot\frac{\pi g^2}{d}(a-\cot\pi\tau)$. The standard deviation is $A_pM=\frac{2M}{\kappa\sqrt{E_p}|h_p|}\cdot\frac{\pi g}{d\sin\pi\tau}$. By dividing we get the first formula. Next, we have $a\sin\pi\tau-\cos\pi\tau=\sqrt{1+a^2}\sin(\pi\tau-\varphi)$, with $\varphi\in(0,\pi)$ given by $\cot\varphi=a$. This is positive for $\tau>\varphi/\pi$, and $1-\varphi/\pi=\frac{1}{2}+\frac{1}{\pi}\arctan a$, as claimed.
\end{proof}

Thus the arctangent law from section 5 survives in this completely regular setting, as a proportion of the gap. With $a=0$ the lower half of each gap prefers the minus sign, and the upper half prefers the plus sign. With $a$ big the minus signs are confined to a small region, just above each s-wave resonance. Observe also that at the ends of the gap, $\tau=0$ and $\tau=1$, the probabilities are $\Phi(-b)$ and $\Phi(b)$, not depending on $a$. So very close to an s-wave resonance, the position of the doorway does not matter. The plus sign is the most likely at the point where $\tan\pi\tau=-a$, with probability $\Phi(b\sqrt{1+a^2})$, and when $a$ is big, this is close to the middle of the gap.

\begin{center}
\begin{tikzpicture}[xscale=8,yscale=3]
\draw[->] (0,0)--(1.08,0) node[right] {$\tau$};
\draw[->] (0,0)--(0,1.15) node[above] {$q(\tau)$};
\draw[dashed] (0,1)--(1,1); \draw[dashed] (0,.5)--(1,.5); \draw[brown,thick] (1,0)--(1,1.05);
\draw[brown,thick] (0,0)--(0,1.05);
\draw[blue,very thick] plot coordinates {(0.000,0.159)(0.020,0.159)(0.040,0.161)(0.060,0.163)(0.080,0.166)(0.100,0.171)(0.120,0.176)(0.140,0.183)(0.160,0.190)(0.180,0.199)(0.200,0.209)(0.220,0.220)(0.240,0.233)(0.260,0.247)(0.280,0.262)(0.300,0.278)(0.320,0.296)(0.340,0.315)(0.360,0.335)(0.380,0.356)(0.400,0.379)(0.420,0.402)(0.440,0.426)(0.460,0.450)(0.480,0.475)(0.500,0.500)(0.520,0.525)(0.540,0.550)(0.560,0.574)(0.580,0.598)(0.600,0.621)(0.620,0.644)(0.640,0.665)(0.660,0.685)(0.680,0.704)(0.700,0.722)(0.720,0.738)(0.740,0.753)(0.760,0.767)(0.780,0.780)(0.800,0.791)(0.820,0.801)(0.840,0.810)(0.860,0.817)(0.880,0.824)(0.900,0.829)(0.920,0.834)(0.940,0.837)(0.960,0.839)(0.980,0.841)(1.000,0.841)};
\draw[magenta,very thick] plot coordinates {(0.000,0.159)(0.020,0.209)(0.040,0.269)(0.060,0.337)(0.080,0.412)(0.100,0.490)(0.120,0.569)(0.140,0.645)(0.160,0.715)(0.180,0.777)(0.200,0.830)(0.220,0.873)(0.240,0.907)(0.260,0.933)(0.280,0.953)(0.300,0.967)(0.320,0.977)(0.340,0.984)(0.360,0.989)(0.380,0.992)(0.400,0.995)(0.420,0.996)(0.440,0.997)(0.460,0.998)(0.480,0.998)(0.500,0.999)(0.520,0.999)(0.540,0.999)(0.560,0.999)(0.580,0.999)(0.600,0.999)(0.620,0.999)(0.640,0.999)(0.660,0.999)(0.680,0.999)(0.700,0.999)(0.720,0.998)(0.740,0.998)(0.760,0.997)(0.780,0.996)(0.800,0.995)(0.820,0.993)(0.840,0.990)(0.860,0.985)(0.880,0.979)(0.900,0.970)(0.920,0.957)(0.940,0.939)(0.960,0.914)(0.980,0.882)(1.000,0.841)};
\draw[black,very thick] plot coordinates {(0.000,0.500)(0.020,0.523)(0.040,0.546)(0.060,0.568)(0.080,0.590)(0.100,0.612)(0.120,0.633)(0.140,0.652)(0.160,0.671)(0.180,0.689)(0.200,0.706)(0.220,0.721)(0.240,0.736)(0.260,0.749)(0.280,0.761)(0.300,0.772)(0.320,0.781)(0.340,0.790)(0.360,0.797)(0.380,0.804)(0.400,0.809)(0.420,0.814)(0.440,0.817)(0.460,0.819)(0.480,0.821)(0.500,0.821)(0.520,0.821)(0.540,0.819)(0.560,0.817)(0.580,0.814)(0.600,0.809)(0.620,0.804)(0.640,0.797)(0.660,0.790)(0.680,0.781)(0.700,0.772)(0.720,0.761)(0.740,0.749)(0.760,0.736)(0.780,0.721)(0.800,0.706)(0.820,0.689)(0.840,0.671)(0.860,0.652)(0.880,0.633)(0.900,0.612)(0.920,0.590)(0.940,0.568)(0.960,0.546)(0.980,0.523)(1.000,0.500)};
\node[left] at (0,1) {$1$}; \node[left] at (0,.5) {$1/2$}; \node[below] at (0,0) {$0$}; \node[below] at (1,0) {$1$};
\node[blue] at (.62,.38) {$a=0$}; \node[magenta] at (.13,.9) {$a=3$}; \node at (.5,.74) {offset};
\end{tikzpicture}

{\small Figure 4. The sign law in a gap between 2 s-wave resonances: $b=1$ with $a=0$ (blue) and $a=3$ (magenta), and a pure offset with $c=0.92$ (black).}
\end{center}

The pure offset model corresponds to the limit $b\to0$, with $c=ab$ fixed, and here the result is as follows.

\begin{theorem}
In the picket fence model with an offset $B$ at $1$ eV, and random part of size $M$, we have
$$q(\tau)=\Phi(c\sin\pi\tau)\quad,\quad c=\frac{\kappa Bd}{2\pi M}\cdot\frac{|h_p|}{g}$$
and so the best place for seeing the sign of the offset is the middle of the gaps, with the probability of a plus sign there, for a given ratio $|h_p|/g$, not depending on the energy.
\end{theorem}

\begin{proof}
The mean of $P_p$ is $B/\sqrt{E_p}$, and by dividing by the standard deviation found in the previous proof, the factors $\sqrt{E_p}$ cancel, and we obtain the formula in the statement.
\end{proof}

When $|h_p|/g$ has its typical value, this number $c$ is the reduced size from section 4, and for thorium below 250 eV we have seen there that we have $c=0.92$. The probability of a plus sign is then 0.82 in the middle of the gaps, and 0.71 on average over the gap, as computed by {\tt fence.py}. So even with the offset fitted below 250 eV, about 3 in 10 signs should be minus, at all energies, if there is no selection by size.

The picket fence is a perfectly ordered sequence of resonances. True resonances are chaotic, with Gaussian amplitudes, and with the energies being like the eigenvalues of a random matrix. We compute now the sign law in this case, with the offset, the doorway and the random part all included. Surprisingly, the result is simpler than for the picket fence, without any normal integral.

Let $\rho=1/d$ be the density of the s-wave resonances, let $g^2$ be now the average of the numbers $g_s^2$, and set $S=\rho g^2$, which is the average strength per unit of energy. The result that we need comes from the theory of time delays in chaotic scattering.

\begin{proposition}
For a big matrix in the Gaussian orthogonal ensemble, with independent Gaussian amplitudes $g_s$, at the center of the spectrum, consider the following variables:
$$f=\frac{F}{\pi S}\quad,\quad K=\frac{\pi\rho(1+f^2)}{f'}$$
In the limit, these are independent, with $f$ following the standard Cauchy law, and with $K$ following the chi-square law with $3$ degrees of freedom.
\end{proposition}

\begin{proof}
Consider the scattering matrix with one open channel, $e^{i\vartheta}=(1+if)/(1-if)$. The phase is $\vartheta=2\arctan f$, and its derivative with respect to the energy, which is the time delay, is $2f'/(1+f^2)=2\pi\rho/K$. The joint law of the phase and of the time delay was found in \cite{bfb}, \cite{fso}, \cite{gmb}. For perfect coupling, which is our normalization here, these are independent, with the phase being uniform, and with the inverse time delay, in units of the inverse average, following the gamma law of parameter $1+\beta/2$ and rate $\beta/2$, where $\beta=1$ for the orthogonal ensemble. This is the law of $K$, and we get a chi-square variable with 3 degrees of freedom.
\end{proof}

For a picket fence we have $f=-\cot\pi\tau$ and $f'=\pi\rho/\sin^2\pi\tau$, so $f$ is a Cauchy variable too, when $\tau$ is uniform, but $K=1$ is constant. This is the limit $\beta\to\infty$ of the above gamma laws, as it should be for a crystal of eigenvalues. So passing from order to chaos amounts to making $K$ random.

\begin{theorem}
Consider chaotic resonances, with a doorway of strength $\lambda>0$, with constant $a$, and with random part of size $M$. With $b=\lambda g|h_p|/M$ as before, the probability of a plus sign is the average over $\psi\in[0,\pi]$ of
$$G\left(b(a\sin\psi-\cos\psi)\right)\quad,\quad G(u)=\frac{1}{2}+\frac{1}{\pi}\left(\arctan u+\frac{u}{1+u^2}\right)$$
so this is the formula for the picket fence, with the normal distribution function $\Phi$ replaced by $G$.
\end{theorem}

\begin{proof}
The mean of $P_p$ is $\frac{2\lambda}{\kappa\sqrt{E_p}}\cdot\pi S(a+f)$, and the standard deviation is $\frac{2M}{\kappa\sqrt{E_p}|h_p|}\cdot\sqrt{F'}$, with $F'=\pi Sf'=\pi^2S\rho(1+f^2)/K$. Their quotient is
$$\frac{\lambda|h_p|}{M}\sqrt{\frac{S}{\rho}}\cdot\frac{a+f}{\sqrt{1+f^2}}\cdot\sqrt K=b(a\sin\psi-\cos\psi)\sqrt K$$
with $f=-\cot\psi$, and with $\psi$ being uniform in $[0,\pi]$, independent from $K$. So with $z$ being a standard Gaussian variable, independent from everything, the sign is plus when $z/\sqrt K<u$, where $u=b(a\sin\psi-\cos\psi)$. The density of $z/\sqrt K$ is that of a Student variable, proportional to $(1+v^2)^{-2}$, and integrating this from $-\infty$ to $u$ gives the function $G(u)$ in the statement.
\end{proof}

The above is for a resonance $E_p$ taken at random, with no selection by size. For a doorway as in section 5, having its own background, the same result holds in the limit where $\Gamma$ is much bigger than $d$, with $a=2(E_d-E)/\Gamma$. Indeed, $F$ is then obtained from a Cauchy variable by a real fractional linear transformation, and after subtracting the constant, what is left is a rotation of the phase, which changes neither the law of $f$, nor the law of $K$.

For the pure offset, the average can be fully computed, as follows.

\begin{theorem}
For chaotic resonances with an offset $B$ at $1$ eV, and with the parameter $c=\kappa Bd|h_p|/(2\pi Mg)$ as before, the probability of a plus sign is
$$q=\frac{1}{2}+\frac{2}{\pi^2}\left(\frac{{\rm arcsinh}\,c}{\sqrt{1+c^2}}+\int_0^c\frac{{\rm arcsinh}\,y}{y\sqrt{1+y^2}}\,dy\right)$$
which for small $c$ is $q\simeq\frac{1}{2}+\frac{4c}{\pi^2}$. For the picket fence, the average over the gap is $q\simeq\frac{1}{2}+\frac{\sqrt2\,c}{\pi^{3/2}}$, for small $c$.
\end{theorem}

\begin{proof}
As before, we obtain that $q$ is the average of $G(c\sin\psi)$. We use the following formula, which is elementary:
$$\frac{1}{\pi}\int_0^\pi\frac{\sin\psi}{1+c^2\sin^2\psi}\,d\psi=\frac{2\,{\rm arcsinh}\,c}{\pi c\sqrt{1+c^2}}$$
Multiplied by $c$, this is the average of $u/(1+u^2)$, with $u=c\sin\psi$. Also, this is the derivative with respect to $c$ of the average of $\arctan u$. This gives the formula of $q$, and then the estimate for small $c$. For the picket fence the average of $\Phi(c\sin\psi)$ is $\frac{1}{2}+\frac{1}{\sqrt{2\pi}}\cdot\frac{2c}{\pi}$ for small $c$, as stated.
\end{proof}

The quotient between the 2 slopes is $\sqrt{8/\pi}=1.60$, which is the average of $\sqrt K$. So chaos helps, and makes the sign of an offset easier to see, on average, than for the ordered resonances.

\begin{center}
\begin{tikzpicture}[xscale=2.2,yscale=7]
\draw[magenta,very thick] plot coordinates {(0.010,0.5041)(0.081,0.5327)(0.152,0.5610)(0.223,0.5885)(0.294,0.6149)(0.365,0.6400)(0.436,0.6636)(0.507,0.6856)(0.578,0.7061)(0.649,0.7250)(0.720,0.7423)(0.791,0.7583)(0.862,0.7728)(0.933,0.7861)(1.004,0.7983)(1.075,0.8094)(1.146,0.8196)(1.217,0.8289)(1.288,0.8374)(1.359,0.8452)(1.430,0.8524)(1.501,0.8591)(1.572,0.8652)(1.643,0.8709)(1.714,0.8761)(1.785,0.8810)(1.856,0.8855)(1.927,0.8897)(1.998,0.8937)(2.069,0.8974)(2.141,0.9008)(2.212,0.9041)(2.283,0.9071)(2.354,0.9100)(2.425,0.9127)(2.496,0.9152)(2.567,0.9177)(2.638,0.9199)(2.709,0.9221)(2.780,0.9242)(2.851,0.9261)(2.922,0.9280)(2.993,0.9297)(3.064,0.9314)(3.135,0.9330)(3.206,0.9345)(3.277,0.9360)(3.348,0.9374)(3.419,0.9388)(3.490,0.9400)(3.561,0.9413)(3.632,0.9425)(3.703,0.9436)(3.774,0.9447)(3.845,0.9458)(3.916,0.9468)(3.987,0.9478)(4.058,0.9487)(4.129,0.9496)(4.200,0.9505)};
\draw[blue,very thick] plot coordinates {(0.010,0.5025)(0.081,0.5206)(0.152,0.5385)(0.223,0.5563)(0.294,0.5740)(0.365,0.5914)(0.436,0.6085)(0.507,0.6252)(0.578,0.6416)(0.649,0.6575)(0.720,0.6730)(0.791,0.6880)(0.862,0.7024)(0.933,0.7163)(1.004,0.7296)(1.075,0.7424)(1.146,0.7545)(1.217,0.7661)(1.288,0.7771)(1.359,0.7875)(1.430,0.7974)(1.501,0.8067)(1.572,0.8155)(1.643,0.8237)(1.714,0.8315)(1.785,0.8387)(1.856,0.8455)(1.927,0.8519)(1.998,0.8579)(2.069,0.8635)(2.141,0.8687)(2.212,0.8736)(2.283,0.8782)(2.354,0.8825)(2.425,0.8865)(2.496,0.8902)(2.567,0.8938)(2.638,0.8971)(2.709,0.9002)(2.780,0.9031)(2.851,0.9058)(2.922,0.9084)(2.993,0.9109)(3.064,0.9132)(3.135,0.9154)(3.206,0.9174)(3.277,0.9194)(3.348,0.9213)(3.419,0.9231)(3.490,0.9248)(3.561,0.9264)(3.632,0.9279)(3.703,0.9294)(3.774,0.9308)(3.845,0.9322)(3.916,0.9335)(3.987,0.9348)(4.058,0.9360)(4.129,0.9371)(4.200,0.9382)};
\draw[->] (0,.5)--(4.3,.5) node[right] {$c$};
\draw[->] (0,.5)--(0,1.05) node[above] {$q$};
\draw[dashed] (0,1)--(4.2,1);
\node[left] at (0,.5) {$1/2$}; \node[left] at (0,1) {$1$};
\foreach \x in {1,2,3,4} {\draw (\x,.49)--(\x,.51); \node[below] at (\x,.49) {$\x$};}
\draw[brown,dashed] (.92,.5)--(.92,.784);
\node[magenta] at (1.35,.9) {chaotic}; \node[blue] at (1.9,.76) {picket fence};
\end{tikzpicture}

{\small Figure 5. The average probability of a plus sign, in the offset model. The dashed line is at the value $c=0.92$ found for thorium.}
\end{center}

With the value $c=0.92$ found for thorium below 250 eV we obtain $q=0.78$, instead of the value 0.71 for the picket fence. This is for p-wave amplitudes $h_p$ having the typical size. If these are taken to be Gaussian as well, the average goes down to 0.71, so we are back to about 3 minus signs in 10. These computations are done in the program {\tt chaos.py}, which also checks Proposition 6.4 and Theorem 6.5 on random matrices.

\section{The joint law of signs}

For a doorway the signs at different energies are not independent, because the function $F$ changes slowly. In this section we compute the joint law of 2 signs, for the doorway part alone, without the random part. We work with chaotic resonances, at density $\rho=1/d$, as in section 6.

As before, we write $F=\pi S(a+f)$, with $f$ being a centered Cauchy variable, and with $q=\frac{1}{2}+\frac{1}{\pi}\arctan a$ being the probability of a plus sign. We use the phase $\vartheta=2\arctan f$ of the scattering matrix. This phase increases with the energy, and its winding number counts the resonances.

\begin{proposition}
The phases at $2$ energies at distance $r$ are $\vartheta$ and $\vartheta+\varphi$, with $\vartheta$ being uniform, and independent from the relative phase $\varphi$. The probability of having $2$ plus signs is
$$Q=q^2+2\sum_{k=1}^\infty\left(\frac{\sin\pi kq}{\pi k}\right)^2{\rm Re}\,m_k\quad,\quad m_k=\mathbb E(e^{ik\varphi})$$
so the joint law of the $2$ signs depends only on the law of $\varphi$ modulo $2\pi$, which is the same for all the values of $a$.
\end{proposition}

\begin{proof}
At the local scale, the law of the scattering matrices is invariant when multiplying all of them by the same number of modulus 1, which gives the first assertion. Next, the sign is plus when $\tan(\vartheta/2)>-a$, which means that $\vartheta$ is in an arc $I$ of length $2\pi q$. The Fourier coefficients of the indicator function of $I$ have modulus $\sin(\pi kq)/\pi k$, and by taking the average over $\vartheta$ of $1_I(\vartheta)1_I(\vartheta+\varphi)$, and then the average over $\varphi$, we get the formula in the statement.
\end{proof}

It remains to find the law of $\varphi$. For systems without time reversal symmetry this can be done by supersymmetry \cite{fso}, and for systems with time reversal symmetry, which is our case, the number $m_1$ comes from the celebrated integral in \cite{vwz}. We will use here the method in \cite{kst}, \cite{qva}, which is elementary, and gives all the numbers $m_k$ at the same time. The idea is to add the resonances one by one.

\begin{proposition}
Let $U$ be an $N\times N$ matrix in the circular orthogonal ensemble, let $v$ be a real unit vector, and define $S(z)$ with $|z|=1$ by $\langle(U+z)(U-z)^{-1}v,v\rangle=\frac{1+S(z)}{1-S(z)}$. Then for any $z_1,\ldots,z_n$ the joint law of $S(z_1),\ldots,S(z_n)$ is that of the last step of
$$S_1(z)=z\gamma\quad,\quad S_{j+1}(z)=z\,\frac{\alpha_j+S_j(z)}{1+\bar\alpha_jS_j(z)}\quad,\quad j=1,\ldots,N-1$$
with $\gamma,\alpha_1,\ldots,\alpha_{N-1}$ independent, with $\gamma$ uniform on the unit circle, and with $\alpha_j$ having a uniform phase, and $|\alpha_j|^2$ following the beta law of parameters $1,j/2$.
\end{proposition}

\begin{proof}
The number $\langle(U+z)(U-z)^{-1}v,v\rangle$ is the Carath\'eodory function of the spectral measure of $U$ with respect to $v$, and $S(z)/z$ is the corresponding Schur function. The recursion in the statement is the Schur algorithm, read backwards. The fact that the coefficients are independent, with the above laws, is the main result in \cite{kne}, at $\beta=1$. For general $\beta$ the parameters are $1,\beta j/2$.
\end{proof}

Thus the joint law of any number of signs is given by a Markov chain, having the number of resonances as time. As a first application, we can find the law of the time delay for matrices of any size, and recover in this way the law of $K$ in Proposition 6.4, with an elementary proof.

\begin{theorem}
Let $\Delta_N$ be the derivative of the phase of $S(z)$, with respect to the phase of $z$. Then $1/\Delta_N$ follows the beta law of parameters $3/2,(N-1)/2$, for any $N\geq2$. In particular, with $N\to\infty$, the variable $N/\Delta_N$ follows the chi-square law with $3$ degrees of freedom.
\end{theorem}

\begin{proof}
By taking the derivative in the recursion in Proposition 7.2, we have $\Delta_1=1$, and
$$\Delta_{j+1}=1+R_j\Delta_j\quad,\quad R_j=\frac{1-|\alpha_j|^2}{|1+\bar\alpha_jS_j|^2}$$
Since $\alpha_j$ has a uniform phase, we can replace here $S_j$ by 1, and $R_j$ is independent from $\Delta_j$. Now set $\frac{1-\alpha_j}{1+\alpha_j}=r+iy$, so that $R_j=r$. The density of $\alpha_j$ is proportional to $(1-|\alpha_j|^2)^{j/2-1}$, and by changing the variables, the density of $(r,y)$ is proportional to
$$\frac{r^{j/2-1}}{((1+r)^2+y^2)^{j/2+1}}$$
By integrating over $y$, the density of $r$ is proportional to $r^{j/2-1}(1+r)^{-j-1}$. This means that we can write $R_j=X/Y$, with $X,Y$ being independent, following the gamma laws of parameters $j/2$ and $j/2+1$. We conclude by recurrence. Assume that $1/\Delta_j$ follows the beta law of parameters $3/2,(j-1)/2$, or equals 1, at $j=1$. Since the sum of these parameters is $j/2+1$, the variable $Z=Y/\Delta_j$ follows the gamma law of parameter $3/2$, and we have
$$\frac{1}{\Delta_{j+1}}=\frac{Y}{Y+X\Delta_j}=\frac{Z}{Z+X}$$
which follows the beta law of parameters $3/2,j/2$, as desired. The last assertion follows by letting $N\to\infty$.
\end{proof}

The program {\tt delay.py} checks this result, on random matrices. In order to discuss now the law of $\varphi$, observe that when $N$ is big the steps are small, and so the relative phase of 2 energies becomes a diffusion, in the spirit of \cite{kst}. The result, which is known, is as follows.

\begin{theorem}
Let $x=2\pi r/d$ be the average value of $\varphi$. In the limit of big matrices, for any fixed $x>0$, the law of $\varphi$ is the law at time $x$ of the diffusion with generator
$$\frac{\partial}{\partial\varphi}+\frac{4}{x}(1-\cos\varphi)\frac{\partial^2}{\partial\varphi^2}$$
started at $\varphi=0$, and the numbers $m_k=m_k(x)$ are the bounded solutions of the system
$$xm_k'=ikxm_k+2k^2(m_{k+1}-2m_k+m_{k-1})$$
with $m_0=1$, and with $m_k(0)=1$ for any $k$.
\end{theorem}

\begin{proof}
For the convergence we refer to \cite{kst}, and for the system to \cite{lqv}, \cite{qva}, and here is the idea. For small $\alpha$, the map $S\to(\alpha+S)/(1+\bar\alpha S)$ changes the phase of $S$ by $2{\rm Im}(\alpha\bar S)$, plus second order terms whose average over the phase of $\alpha$ is 0. So the relative phase of $S,S'$ changes by $2{\rm Im}(\alpha(\bar S'-\bar S))$, having variance $2|\alpha|^2|S-S'|^2=4|\alpha|^2(1-\cos\varphi)$. At step $j$ the average of $|\alpha_j|^2$ is $2/j$, at first order. Also, at each step the multiplication by $z$ adds to the relative phase an angle $\omega$, with $N\omega=x$. With $y=j\omega$ as time, the variance per unit of time is $8(1-\cos\varphi)/y$, and the drift is 1, which gives the generator. By applying it to $e^{ik\varphi}$ we obtain the system.
\end{proof}

Observe that this is a statement about 2 energies at a given distance, which is all that we need. When the distance changes, the relative phase is an increasing function of it, and not a diffusion.

The system in Theorem 7.4 is easy to solve on a computer, because it is linear, and the modes with $k$ big are strongly damped. The program {\tt pairs.py} does this, and also checks Proposition 7.2 at $N=4$. Here are the results, in the form of the correlation $(Q-q^2)/(q-q^2)$ between the 2 signs:

\begin{center}\small
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
Distance $r/d$&0.1&0.25&0.5&1&2&5\\
\hline
$a=0$&0.706&0.429&0.202&0.078&0.025&0.005\\
$a=1$&0.639&0.339&0.127&0.036&0.008&0.001\\
$a=2$&0.531&0.215&0.046&0.005&0.000&0.000\\
$a=5$&0.288&0.038&$-0.012$&$-0.005$&$-0.001$&0.000\\
\hline
\end{tabular}

\smallskip
{\small Table 3. The correlation between the signs at 2 energies, for a doorway.}
\end{center}

As we can see, the correlation is big only when the distance is smaller than the spacing between the s-wave resonances. At small distances we have a simple result, as follows.

\begin{proposition}
The probability for the signs at $2$ energies at distance $r$ to be different is at most $2r/d$, with equality at first order, when $r\to0$, for any value of $a$.
\end{proposition}

\begin{proof}
When the signs are different, the function $a+f$ changes sign at least once between the 2 energies. The changes of sign occur at the poles and at the zeros, and by Proposition 5.2 there is one of each in each gap, so their average number is $2r/d$. This gives the estimate. Now observe that, for $\varphi$ smaller than the lengths $2\pi q,2\pi(1-q)$ of the 2 arcs, the probability of having different signs, given $\varphi$, is exactly $2\varphi/2\pi$. On the other hand, $\varphi/x$ is the average of $\Delta_N/N$ over an interval, and by Theorem 7.3 the moments of this variable of order smaller than $3/2$ are bounded. So the values of $\varphi$ which are not small do not contribute to the average of $\varphi/x$, in the limit, and we get $2x/2\pi=2r/d$.
\end{proof}

At big distances things are more complicated. We will need the following estimate for the above system, where the idea is that the neighboring modes rotate at different speeds, and so they do not help each other.

\begin{proposition}
Let $p=1$ or $p=2$, and consider functions $u_k(x)$ with $k\geq p$, satisfying
$$xu_k'=ikxu_k+2k^2(u_{k+1}-2u_k+u_{k-1})+h_k$$
with $u_{p-1}=0$, and decaying faster than any power of $k$, locally uniformly in $x$. If $\sum_kk^2|h_k|^2=O(x^{-10})$, then $\sum_kk^2|u_k|^2$ is $O(x^{-8})$ for $p=1$, and $O(x^{-10})$ for $p=2$.
\end{proposition}

\begin{proof}
We use the time $t=\log x$, and the quantities $A=\sum_kk^2|u_k|^2$ and $B=\sum_k(k+1)^4|u_{k+1}-u_k|^2$, with $k\geq p-1$ in the second sum. With $e_k=4(k^4+(k+1)^4)$ we have
$$\frac{dA}{dt}=-8\sum_kk^4|u_k|^2+\sum_ke_k{\rm Re}(\bar u_ku_{k+1})+O(\sqrt{A}\,x^{-5})$$
In order to deal with the middle term, set $b_k=\min(e_k,100k^2)$, and consider
$$A'=A-\frac1x\sum_kb_k{\rm Im}(\bar u_ku_{k+1})$$
Then $A'=(1+O(1/x))A$. When taking the derivative of the correction, the rotation terms $ikxu_k$ produce $\sum_kb_k{\rm Re}(\bar u_ku_{k+1})$, and the other terms can be estimated by summing by parts, so that we obtain
$$\frac{dA'}{dt}=-H+O\left(\frac{A+B}{x}\right)+O(\sqrt{A}\,x^{-5})$$
$$H=8\sum_kk^4|u_k|^2-\sum_k(e_k-b_k){\rm Re}(\bar u_ku_{k+1})$$
Now by using $2{\rm Re}(\bar u_ku_{k+1})=|u_k|^2+|u_{k+1}|^2-|u_{k+1}-u_k|^2$ we have
$$H=\sum_k\left(8k^4-\frac{e_{k-1}-b_{k-1}+e_k-b_k}{2}\right)|u_k|^2+\frac12\sum_k(e_k-b_k)|u_{k+1}-u_k|^2$$
Since $e_1=68$ and $e_2=388$ we have $b_k=e_k$ for $k=1,2$, and the coefficient of $|u_k|^2$ is $8$ and $128$ for $k=1,2$, then $424$ for $k=3$, and $76k^2-100k+46$ for $k\geq4$. So $H\geq8A$ for $p=1$, and $H\geq12A$ for $p=2$, and also $B\leq cH$ for some constant $c$. We conclude that
$$\frac{d\sqrt{A'}}{dt}\leq-\left(c_p+O(e^{-t})\right)\sqrt{A'}+O(e^{-5t})\quad,\quad c_1=4\quad,\quad c_2=6$$
and by integrating we get $\sqrt A=O(x^{-4})$ for $p=1$, and $\sqrt A=O(x^{-5})$ for $p=2$, as claimed.
\end{proof}

We can now find the covariance of the signs at big distances, as follows.

\begin{theorem}
For the signs at $2$ energies at distance $r$, and with $x=2\pi r/d\to\infty$, we have
$$Q-q^2=\frac{4(3-a^2)}{\pi^2(1+a^2)^2x^2}+O(x^{-4})$$
which is positive for $|a|<\sqrt3$, and negative for $|a|>\sqrt3$. At the transition $|a|=\sqrt3$ we have
$$Q-q^2=\frac{27+2\cos x}{\pi^2x^4}+O(x^{-5})$$
so the covariance is positive too, at big distances, with oscillations.
\end{theorem}

\begin{proof}
We look first for solutions of the system which are series in $1/x$. The coefficients are found one by one, and the terms of order 2 and 4 are as follows, with the odd terms being purely imaginary, and with the term of order $j$ of $m_k$ vanishing for $k>j$:
$$m_1:\ \frac{6}{x^2}-\frac{188}{x^4}\quad,\quad m_2:\ -\frac{8}{x^2}+\frac{824}{x^4}\quad,\quad m_3:\ -\frac{1008}{x^4}\quad,\quad m_4:\ \frac{384}{x^4}$$
Let $P_k$ be these series, up to order 5, and set $u_k=m_k-P_k$. The numbers $m_k$ decay with $k$ as needed, by \cite{lqv}, so Proposition 7.6 with $p=1$ applies, and gives $u_k=O(x^{-4})$. Next, we set $v_2=u_2-8iu_1/x$, and $v_k=u_k$ for $k\geq3$. In the equation of $v_2$ the terms $8u_1$ cancel, and we are left with terms of type $u_k/x$, which are $O(x^{-5})$. So Proposition 7.6 with $p=2$ applies, and gives
$$m_1=P_1+O(x^{-4})\quad,\quad\sum_{k\geq2}|m_k-P_k|=O(x^{-5})$$
by Cauchy-Schwarz. By Proposition 7.1, in order to get the covariance we must sum the numbers $2\sin^2(\pi kq){\rm Re}\,m_k/\pi^2k^2$, and at order 2 we obtain
$$\frac{2}{\pi^2x^2}\left(6\sin^2\pi q-\frac{8\sin^22\pi q}{4}\right)=\frac{4\sin^2\pi q}{\pi^2x^2}(3-4\cos^2\pi q)$$
which with $\sin^2\pi q=\frac{1}{1+a^2}$ and $\cos^2\pi q=\frac{a^2}{1+a^2}$ gives the first formula.

At the transition we have $q=1/6$ or $q=5/6$, the terms of order 2 cancel, and those of order 4 give $27/\pi^2x^4$. But we still need to know $m_1$ at order 4, and for this we use the known pair correlation function of the Gaussian orthogonal ensemble \cite{meh}. With $s(y)=\sin y/y$ and $y=x/2$, this gives, via \cite{lqv},
$$1+2\sum_{k\geq1}{\rm Re}\,m_k=1-s(y)^2-s'(y)\int_y^\infty s(t)dt=1-\frac{4}{x^2}+\frac{24+8\cos x}{x^4}+O(x^{-5})$$
The coefficients of the series $P_k$ give $-4$ at order 2, and $24$ at order 4, so the oscillating term comes from $m_1$, and we have ${\rm Re}(m_1-P_1)=4\cos x/x^4+O(x^{-5})$. Since the coefficient of ${\rm Re}\,m_1$ in the covariance is $2\sin^2(\pi q)/\pi^2=1/2\pi^2$, this gives the second formula.
\end{proof}

The program {\tt transition.py} computes these coefficients, and checks the formula at the transition. For $r/d=20$ and $r/d=20.5$ the numbers $\pi^2x^4(Q-q^2)$ are 29.03 and 25.06, to be compared with 29 and 25.

It is remarkable that the threshold is $|a|=\sqrt3$, which corresponds to signs which are 5 times more likely than the opposite signs. In practice this means that a doorway having a strong preference for a sign produces signs which are practically independent, apart from this common preference.

\begin{center}
\begin{tikzpicture}[xscale=4,yscale=3.4]
\draw[magenta,very thick] plot coordinates {(0,1)(0.002,0.9927)(0.007,0.9735)(0.012,0.9553)(0.017,0.9376)(0.023,0.9206)(0.028,0.9039)(0.033,0.8877)(0.038,0.8719)(0.043,0.8564)(0.048,0.8412)(0.054,0.8264)(0.059,0.8119)(0.064,0.7977)(0.069,0.7837)(0.074,0.7701)(0.079,0.7567)(0.085,0.7435)(0.090,0.7306)(0.095,0.7180)(0.100,0.7055)(0.120,0.6595)(0.153,0.5910)(0.185,0.5300)(0.218,0.4757)(0.251,0.4273)(0.284,0.3844)(0.316,0.3464)(0.349,0.3127)(0.382,0.2830)(0.414,0.2568)(0.447,0.2336)(0.480,0.2133)(0.513,0.1954)(0.545,0.1796)(0.578,0.1657)(0.611,0.1535)(0.643,0.1427)(0.676,0.1332)(0.709,0.1247)(0.742,0.1172)(0.774,0.1104)(0.807,0.1044)(0.840,0.0989)(0.872,0.0938)(0.905,0.0892)(0.938,0.0850)(0.971,0.0810)(1.003,0.0774)(1.036,0.0739)(1.069,0.0707)(1.101,0.0676)(1.134,0.0648)(1.167,0.0620)(1.199,0.0594)(1.232,0.0570)(1.265,0.0547)(1.298,0.0524)(1.330,0.0504)(1.363,0.0484)(1.396,0.0465)(1.428,0.0447)(1.461,0.0431)(1.494,0.0415)(1.527,0.0400)(1.559,0.0386)(1.592,0.0373)(1.625,0.0360)(1.657,0.0348)(1.690,0.0337)(1.723,0.0326)(1.756,0.0316)(1.788,0.0307)(1.821,0.0298)(1.854,0.0289)(1.886,0.0281)(1.919,0.0273)(1.952,0.0265)(1.985,0.0258)(2.017,0.0251)(2.050,0.0244)};
\draw[blue,very thick] plot coordinates {(0,1)(0.002,0.9857)(0.007,0.9498)(0.012,0.9168)(0.017,0.8857)(0.023,0.8563)(0.028,0.8282)(0.033,0.8013)(0.038,0.7756)(0.043,0.7509)(0.048,0.7271)(0.054,0.7042)(0.059,0.6821)(0.064,0.6608)(0.069,0.6402)(0.074,0.6204)(0.079,0.6012)(0.085,0.5826)(0.090,0.5647)(0.095,0.5473)(0.100,0.5305)(0.120,0.4703)(0.153,0.3863)(0.185,0.3172)(0.218,0.2604)(0.251,0.2135)(0.284,0.1748)(0.316,0.1431)(0.349,0.1170)(0.382,0.0956)(0.414,0.0782)(0.447,0.0640)(0.480,0.0524)(0.513,0.0431)(0.545,0.0355)(0.578,0.0294)(0.611,0.0245)(0.643,0.0205)(0.676,0.0174)(0.709,0.0148)(0.742,0.0127)(0.774,0.0110)(0.807,0.0096)(0.840,0.0084)(0.872,0.0075)(0.905,0.0066)(0.938,0.0059)(0.971,0.0052)(1.003,0.0047)(1.036,0.0041)(1.069,0.0037)(1.101,0.0032)(1.134,0.0028)(1.167,0.0025)(1.199,0.0021)(1.232,0.0018)(1.265,0.0016)(1.298,0.0013)(1.330,0.0011)(1.363,0.0009)(1.396,0.0007)(1.428,0.0005)(1.461,0.0004)(1.494,0.0003)(1.527,0.0002)(1.559,0.0001)(1.592,0.0000)(1.625,-0.0000)(1.657,-0.0001)(1.690,-0.0001)(1.723,-0.0001)(1.756,-0.0001)(1.788,-0.0002)(1.821,-0.0002)(1.854,-0.0002)(1.886,-0.0002)(1.919,-0.0002)(1.952,-0.0002)(1.985,-0.0002)(2.017,-0.0002)(2.050,-0.0002)};
\draw[brown,very thick] plot coordinates {(0,1)(0.002,0.9701)(0.007,0.9002)(0.012,0.8390)(0.017,0.7838)(0.023,0.7335)(0.028,0.6872)(0.033,0.6444)(0.038,0.6047)(0.043,0.5678)(0.048,0.5334)(0.054,0.5012)(0.059,0.4711)(0.064,0.4430)(0.069,0.4165)(0.074,0.3917)(0.079,0.3684)(0.085,0.3465)(0.090,0.3259)(0.095,0.3065)(0.100,0.2882)(0.120,0.2268)(0.153,0.1518)(0.185,0.0996)(0.218,0.0632)(0.251,0.0378)(0.284,0.0202)(0.316,0.0081)(0.349,0.0000)(0.382,-0.0053)(0.414,-0.0087)(0.447,-0.0107)(0.480,-0.0118)(0.513,-0.0122)(0.545,-0.0121)(0.578,-0.0118)(0.611,-0.0113)(0.643,-0.0106)(0.676,-0.0100)(0.709,-0.0093)(0.742,-0.0086)(0.774,-0.0080)(0.807,-0.0074)(0.840,-0.0068)(0.872,-0.0063)(0.905,-0.0059)(0.938,-0.0055)(0.971,-0.0051)(1.003,-0.0048)(1.036,-0.0045)(1.069,-0.0043)(1.101,-0.0040)(1.134,-0.0038)(1.167,-0.0036)(1.199,-0.0035)(1.232,-0.0033)(1.265,-0.0032)(1.298,-0.0031)(1.330,-0.0029)(1.363,-0.0028)(1.396,-0.0027)(1.428,-0.0026)(1.461,-0.0025)(1.494,-0.0024)(1.527,-0.0023)(1.559,-0.0022)(1.592,-0.0022)(1.625,-0.0021)(1.657,-0.0020)(1.690,-0.0019)(1.723,-0.0018)(1.756,-0.0018)(1.788,-0.0017)(1.821,-0.0016)(1.854,-0.0016)(1.886,-0.0015)(1.919,-0.0015)(1.952,-0.0014)(1.985,-0.0014)(2.017,-0.0013)(2.050,-0.0013)};
\draw[->] (0,0)--(2.15,0) node[right] {$r/d$};
\draw[->] (0,-.1)--(0,1.12) node[above] {correlation};
\foreach \x in {0.5,1,1.5,2} {\draw (\x,-.02)--(\x,.02); \node[below,scale=.8] at (\x,-.03) {$\x$};}
\node[left] at (0,1) {$1$}; \draw (-.02,1)--(.02,1);
\node[magenta] at (.95,.78) {$a=0$}; \draw[magenta,->] (.85,.77)--(.13,.66); \node[brown] at (.95,.62) {$a=5$}; \draw[brown,->] (.85,.6)--(.11,.26); \node[blue] at (.95,.46) {$a=2$}; \draw[blue,->] (.85,.44)--(.27,.2);
\end{tikzpicture}

{\small Figure 6. The correlation between 2 signs, as a function of the distance.}
\end{center}

We can go back now to our problem with 10 signs. For consecutive p-wave resonances, the energies are random too, with about the same density as the s-wave ones. Let $\bar Q$ be the average of $Q$ over the distance between 2 such neighbors, by using the Wigner law for it. If we assume that the signs form a Markov chain, which is only an approximation, the probability of 10 plus signs is $\bar Q^9/q^8$. Here are the values, compared with those for independent signs, where the probability is $q^{10}$:

\begin{center}\small
\begin{tabular}{|c|c|c|c|c|}
\hline
$a$&$q$&$\bar Q$&independent signs&Markov chain\\
\hline
0&0.500&0.283&0.002&0.006\\
1&0.750&0.578&0.056&0.072\\
2&0.852&0.731&0.203&0.215\\
5&0.937&0.878&0.523&0.524\\
10&0.968&0.938&0.724&0.724\\
\hline
\end{tabular}

\smallskip
{\small Table 4. Probability of 10 equal signs ($a=0$), and of 10 plus signs ($a>0$).}
\end{center}

The chain values are quite accurate. The program {\tt pairs.py} compares them with simulated random matrices, having 160 resonances, and the differences are smaller than 0.004, in all cases. For a doorway centered on the data, the simulation gives about 0.0065. So 10 equal signs are then about 3 times more likely than for fair independent signs, but this is still less than 1 chance in 100. And for doorways far away, the signs can be safely regarded as independent, with the same preference, which is what the offset model says.

\section{Tests for signs and widths}

We can discuss now the testing question, which is the link between the above mathematics and the experiments. We observe some signs $\varepsilon_p$, with known weights, and we want to compare our various models. By level we mean, as usual, the probability of a result at least as good as the observed one, under the assumption to be tested. We begin with the simplest question, whether there is an offset or not. Here there is an optimal test, as follows.

\begin{theorem}
For an offset, given the weights, the probability of a sign pattern $(\varepsilon_p)$ is
$$\mathbb P(\varepsilon)=\prod_p\frac{e^{\beta\varepsilon_px_p/2}}{2\cosh(\beta x_p/2)}$$
which depends on the signs only via the number $T=\sum_p\varepsilon_px_p$. The test rejecting the fair signs when $T$ is large is the most powerful one at its level, for all the values $\beta>0$ at the same time. Its exact level is the proportion of the $2^n$ sign patterns whose value of $T$ is at least the observed one.
\end{theorem}

\begin{proof}
We have $1/(1+e^{-\beta x\varepsilon})=e^{\beta\varepsilon x/2}/(2\cosh(\beta x/2))$ for $\varepsilon=\pm1$, and by taking the product we get the first formula. The ratio between the probabilities at $\beta>0$ and at $\beta=0$ is therefore an increasing function of $T$, so the Neyman-Pearson lemma applies, for any $\beta>0$. Finally, at $\beta=0$ all the sign patterns have the same probability.
\end{proof}

In particular, simply counting the signs is not optimal, unless all weights are equal. If all $n$ signs are plus, the level is $2^{-n}$, whatever the weights are. But as soon as there are a few minus signs, what matters is where they are.

For a doorway the energy $E_d$ is not known, and must be chosen after seeing the data. This choice has a price, which must be included in the level. Also, the interesting question is not whether a doorway is better than fair signs, but whether it is better than an offset. Both questions can be answered in the same way.

\begin{theorem}
Let $L_0(\varepsilon)$ be the maximal probability of the pattern $\varepsilon$ for an offset, over $\beta\in\mathbb R$, and $L_1(\varepsilon)$ be the maximal probability for offsets and for doorways of given width $\Gamma$, over $\beta\in\mathbb R$ and over $E_d$. Consider the test based on the quotient
$$\Lambda(\varepsilon)=\frac{L_1(\varepsilon)}{L_0(\varepsilon)}\geq1$$
and rejecting a given offset when $\Lambda$ is large. Then its exact level is the sum of the probabilities $\mathbb P(\varepsilon)$ for this offset, over the $2^n$ sign patterns having $\Lambda(\varepsilon)$ at least equal to the observed value, and this takes into account the choice of $E_d,\beta$ and of the orientation of the signs. For fair signs the same holds, with $L_0=2^{-n}$.
\end{theorem}

\begin{proof}
The signs take finitely many values, and $\Lambda$ is a function of the signs, when the sizes, energies and amplitudes are given. Since the maximum over $E_d,\beta$ is taken for each pattern in the same way as for the observed one, the choice of these parameters is part of the function $\Lambda$, and the result follows.
\end{proof}

With 16 signs there are 65536 patterns, and everything can be computed without any approximation or simulation, except for the discretization of $E_d,\beta$. The program {\tt onetest.py} does this.

\bigskip

{\bf Testing the widths.} As explained in section 4, a doorway has one more effect, which has nothing to do with the weak interaction. The s-wave resonances near $E_d$ must be stronger than the others. In order to test this, we assume that the amplitudes $g_s$ are Gaussian, and that the average of $g_s^2$ is proportional to
$$m_s=1+R\,\frac{\Gamma^2/4}{(E_s-E_d)^2+\Gamma^2/4}$$
which is the strength of a doorway on a constant background. Here the overall factor is not known, so we maximize over it, and we obtain:

\begin{theorem}
For Gaussian amplitudes as above, with $n$ resonances, the likelihood ratio with respect to the case $R=0$, maximized over the overall factor in both cases, is
$$\Lambda'=\left(\frac{\sum_sg_s^2}{\sum_sg_s^2/m_s}\right)^{n/2}\prod_sm_s^{-1/2}$$
and under the assumption $R=0$, its law does not depend on any unknown parameter.
\end{theorem}

\begin{proof}
For amplitudes of variance $tm_s$, the density at the observed values is proportional to $\prod_s(tm_s)^{-1/2}\exp(-\sum_sg_s^2/2tm_s)$. The maximum over $t$ is at $t=\frac1n\sum_sg_s^2/m_s$, and with this value of $t$ the exponential is $e^{-n/2}$. By dividing by the same quantity at $m_s=1$ we get the formula. As for the last assertion, $\Lambda'$ does not change when multiplying all the amplitudes by the same number.
\end{proof}

As before, we can maximize over $E_d$ and $R$, and the level can be found by simulation, with random Gaussian amplitudes at the given energies. The signs and the widths are different kinds of data, the law of the signs being taken with the resonances given, so their likelihood ratios $\Lambda,\Lambda'$ can be multiplied. This is useful in practice, because the widths of the s-wave resonances are measured in different experiments, with no need for the neutrons to have their spins aligned, and having nothing to do with parity violation. So for a doorway the 2 types of data can confirm each other, or not.

\section{Back to the thorium signs}

We go back now to thorium-232, and to the questions in section 1, with the help of the above results. For the effects below 250 eV we use the asymmetries from \cite{ste}, with the coefficients $A_p$ computed in \cite{fma}, and for the effects above 250 eV we use the cross section differences from \cite{sha}. For the s-wave resonances we use the table in \cite{gun}. The program {\tt levels.py} reads this table, and the average strength is $S=0.80\cdot10^{-4}$.

As a check, we have recomputed the coefficients $A_p$ for the 10 clear effects, from the widths in \cite{ste} and the peak cross sections in \cite{sha}, by using Theorem 2.2. The program {\tt widths.py} finds the published values within 7\%, from 38 to 232 eV. At 8.36 eV we find 19.3 instead of 25.0, and this is not surprising, because the s-wave states below energy 0 are not in our list. Here is now the table of the 16 effects, with their weights, and with the values of $f$:

\begin{center}\small
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$E$ (eV)&sign&$|P|$ (\%)&$A$ (1/eV)&weight $x$&local part $f$\\
\hline
8.36&$+$&1.78&25.0&0.099&$-0.02$\\
38.23&$+$&6.41&27.1&0.141&$0.33$\\
47.07&$+$&2.52&17.3&0.123&$0.89$\\
64.58&$+$&14.16&103.0&0.017&$4.14$\\
98.06&$+$&0.70&12.9&0.042&$0.17$\\
128.17&$+$&2.31&13.6&0.110&$-0.07$\\
167.11&$+$&3.21&33.8&0.022&$5.65$\\
196.20&$+$&0.90&11.4&0.049&$-0.75$\\
202.58&$+$&1.10&11.2&0.062&$-1.24$\\
231.95&$+$&4.77&12.6&0.197&$-0.38$\\
\hline
250.0&$-$&0.35&34.5&0.002&$4.90$\\
302.4&$-$&0.33&10.0&0.019&$2.21$\\
687.2&$+$&9.98&44.1&0.020&$7.51$\\
1517&$+$&1.59&6.0&0.114&$8.08$\\
1898&$-$&0.85&3.5&0.156&$2.75$\\
1967&$-$&7.11&5.8&0.476&$2.67$\\
\hline
\end{tabular}

\smallskip
{\small Table 5. The 16 effects. Weights in meV$^2$/\%. Above 250 eV the values of $|P|$, $A$ are rough, but the weights and $f$ are not.}
\end{center}

Here $f$ is computed from the 234 resonances, with the unseen ones, below 0 and above 4 keV, being replaced by a constant density. Above 250 eV the published quantities are the cross section differences $\Delta\sigma$, and the p-wave widths are not known for the effects at 250.0, 687.2 and 1967 eV, where average values are used for $|P|$ and $A$. As explained in section 3, this does not matter for the weights, which depend only on $\Delta\sigma$ and on $F'$, and we compute them in this way, with a total width of 24.5 meV. The effects at 302.4, 1517 and 1898 eV correspond to known p-wave resonances, and we use the energies of these resonances from \cite{gun}, 302.72, 1516.00 and 1899.19 eV, so that the distances to the s-wave resonances are measured on the same scale.

\bigskip

{\bf The effects below 250 eV.} As explained in section 1, for an offset we have a likelihood ratio of 29, corresponding to 2.6 standard deviations. This is weaker than what the level $2^{-10}=1/1024$ of the 10 signs suggests, and the reason is simple. With the values of $B$ and $M$ there, the probability of 10 plus signs, given the sizes, is only 0.13. So 10 equal signs are a lucky outcome for the offset model too.

A doorway centered on the data gives plus signs where $f$ is positive, and minus signs where $f$ is negative. As Table 5 shows, $f$ is negative, or practically 0, at 5 of the 10 resonances.

\begin{center}
\begin{tikzpicture}[scale=1]
\begin{scope}
\clip (0,-2) rectangle (12.73,2);
\draw[blue] plot coordinates {(0.000,0.161)(0.008,0.164)(0.016,0.168)(0.024,0.172)(0.032,0.175)(0.040,0.179)(0.048,0.183)(0.056,0.186)(0.064,0.190)(0.071,0.194)(0.079,0.197)(0.087,0.201)(0.095,0.205)(0.103,0.209)(0.111,0.213)(0.119,0.217)(0.127,0.221)(0.135,0.224)(0.143,0.228)(0.151,0.232)(0.159,0.236)(0.167,0.240)(0.174,0.245)(0.182,0.249)(0.190,0.253)(0.198,0.257)(0.206,0.261)(0.214,0.265)(0.222,0.270)(0.230,0.274)(0.238,0.278)(0.246,0.283)(0.254,0.287)(0.262,0.292)(0.270,0.296)(0.278,0.301)(0.285,0.305)(0.293,0.310)(0.301,0.315)(0.309,0.320)(0.317,0.324)(0.325,0.329)(0.333,0.334)(0.341,0.339)(0.349,0.344)(0.357,0.349)(0.365,0.354)(0.373,0.359)(0.381,0.365)(0.389,0.370)(0.396,0.375)(0.404,0.381)(0.412,0.386)(0.420,0.392)(0.428,0.397)(0.436,0.403)(0.444,0.409)(0.452,0.415)(0.460,0.421)(0.468,0.427)(0.476,0.433)(0.484,0.439)(0.492,0.445)(0.500,0.452)(0.507,0.458)(0.515,0.465)(0.523,0.471)(0.531,0.478)(0.539,0.485)(0.547,0.492)(0.555,0.499)(0.563,0.506)(0.571,0.514)(0.579,0.521)(0.587,0.529)(0.595,0.537)(0.603,0.545)(0.610,0.553)(0.618,0.561)(0.626,0.570)(0.634,0.578)(0.642,0.587)(0.650,0.596)(0.658,0.605)(0.666,0.615)(0.674,0.624)(0.682,0.634)(0.690,0.644)(0.698,0.655)(0.706,0.665)(0.714,0.676)(0.721,0.687)(0.729,0.699)(0.737,0.710)(0.745,0.723)(0.753,0.735)(0.761,0.748)(0.769,0.761)(0.777,0.774)(0.785,0.788)(0.793,0.803)(0.801,0.818)(0.809,0.833)(0.817,0.849)(0.825,0.866)(0.832,0.883)(0.840,0.901)(0.848,0.919)(0.856,0.939)(0.864,0.959)(0.872,0.979)(0.880,1.001)(0.888,1.024)(0.896,1.048)(0.904,1.073)(0.912,1.099)(0.920,1.127)(0.928,1.156)(0.935,1.186)(0.943,1.219)(0.951,1.253)(0.959,1.290)(0.967,1.329)(0.975,1.370)(0.983,1.414)(0.991,1.462)(0.999,1.514)(1.007,1.569)(1.015,1.629)(1.023,1.695)(1.031,1.767)(1.039,1.846)(1.046,1.933)};
\draw[brown,dashed] (1.187,-2)--(1.187,2);
\draw[blue] plot coordinates {(1.272,-2.000)(1.276,-1.857)(1.281,-1.729)(1.286,-1.612)(1.291,-1.505)(1.295,-1.408)(1.300,-1.318)(1.305,-1.234)(1.310,-1.157)(1.314,-1.085)(1.319,-1.017)(1.324,-0.954)(1.329,-0.895)(1.333,-0.839)(1.338,-0.786)(1.343,-0.736)(1.348,-0.688)(1.353,-0.642)(1.357,-0.599)(1.362,-0.558)(1.367,-0.518)(1.372,-0.480)(1.376,-0.443)(1.381,-0.408)(1.386,-0.374)(1.391,-0.341)(1.395,-0.309)(1.400,-0.278)(1.405,-0.248)(1.410,-0.219)(1.414,-0.190)(1.419,-0.162)(1.424,-0.135)(1.429,-0.109)(1.433,-0.083)(1.438,-0.057)(1.443,-0.032)(1.448,-0.008)(1.452,0.017)(1.457,0.041)(1.462,0.064)(1.467,0.087)(1.471,0.111)(1.476,0.133)(1.481,0.156)(1.486,0.179)(1.490,0.201)(1.495,0.223)(1.500,0.245)(1.505,0.267)(1.509,0.289)(1.514,0.311)(1.519,0.333)(1.524,0.355)(1.528,0.378)(1.533,0.400)(1.538,0.422)(1.543,0.444)(1.547,0.467)(1.552,0.490)(1.557,0.513)(1.562,0.536)(1.566,0.559)(1.571,0.583)(1.576,0.606)(1.581,0.631)(1.585,0.655)(1.590,0.680)(1.595,0.705)(1.600,0.731)(1.604,0.757)(1.609,0.784)(1.614,0.811)(1.619,0.839)(1.623,0.868)(1.628,0.897)(1.633,0.926)(1.638,0.957)(1.642,0.988)(1.647,1.021)(1.652,1.054)(1.657,1.088)(1.661,1.123)(1.666,1.159)(1.671,1.197)(1.676,1.236)(1.680,1.276)(1.685,1.317)(1.690,1.361)(1.695,1.405)(1.699,1.452)(1.704,1.501)(1.709,1.552)(1.714,1.605)(1.718,1.660)(1.723,1.719)(1.728,1.780)(1.733,1.844)(1.737,1.912)(1.742,1.984)};
\draw[brown,dashed] (1.899,-2)--(1.899,2);
\draw[blue] plot coordinates {(2.087,-1.990)(2.092,-1.937)(2.097,-1.887)(2.102,-1.839)(2.107,-1.794)(2.113,-1.750)(2.118,-1.708)(2.123,-1.668)(2.128,-1.630)(2.133,-1.593)(2.138,-1.558)(2.143,-1.524)(2.148,-1.491)(2.153,-1.459)(2.158,-1.429)(2.163,-1.399)(2.168,-1.371)(2.173,-1.343)(2.178,-1.317)(2.183,-1.291)(2.188,-1.266)(2.193,-1.242)(2.198,-1.218)(2.203,-1.195)(2.208,-1.173)(2.214,-1.151)(2.219,-1.130)(2.224,-1.109)(2.229,-1.089)(2.234,-1.070)(2.239,-1.051)(2.244,-1.032)(2.249,-1.014)(2.254,-0.996)(2.259,-0.979)(2.264,-0.962)(2.269,-0.945)(2.274,-0.928)(2.279,-0.912)(2.284,-0.896)(2.289,-0.881)(2.294,-0.866)(2.299,-0.851)(2.304,-0.836)(2.309,-0.821)(2.315,-0.807)(2.320,-0.793)(2.325,-0.779)(2.330,-0.765)(2.335,-0.751)(2.340,-0.738)(2.345,-0.725)(2.350,-0.711)(2.355,-0.698)(2.360,-0.685)(2.365,-0.672)(2.370,-0.660)(2.375,-0.647)(2.380,-0.634)(2.385,-0.622)(2.390,-0.609)(2.395,-0.597)(2.400,-0.584)(2.405,-0.571)(2.410,-0.559)(2.416,-0.546)(2.421,-0.534)(2.426,-0.521)(2.431,-0.508)(2.436,-0.495)(2.441,-0.482)(2.446,-0.469)(2.451,-0.456)(2.456,-0.442)(2.461,-0.429)(2.466,-0.415)(2.471,-0.400)(2.476,-0.386)(2.481,-0.371)(2.486,-0.356)(2.491,-0.340)(2.496,-0.324)(2.501,-0.307)(2.506,-0.290)(2.511,-0.272)(2.516,-0.253)(2.522,-0.233)(2.527,-0.213)(2.532,-0.191)(2.537,-0.168)(2.542,-0.144)(2.547,-0.117)(2.552,-0.089)(2.557,-0.059)(2.562,-0.026)(2.567,0.010)(2.572,0.050)(2.577,0.094)(2.582,0.143)(2.587,0.199)(2.592,0.262)(2.597,0.336)(2.602,0.423)(2.607,0.527)(2.612,0.655)(2.617,0.814)(2.623,1.022)(2.628,1.303)(2.633,1.706)};
\draw[brown,dashed] (2.655,-2)--(2.655,2);
\draw[blue] plot coordinates {(2.688,-1.965)(2.699,-1.600)(2.709,-1.371)(2.719,-1.212)(2.729,-1.095)(2.739,-1.005)(2.749,-0.933)(2.759,-0.873)(2.769,-0.823)(2.779,-0.780)(2.790,-0.743)(2.800,-0.710)(2.810,-0.680)(2.820,-0.654)(2.830,-0.629)(2.840,-0.607)(2.850,-0.587)(2.860,-0.568)(2.871,-0.550)(2.881,-0.534)(2.891,-0.518)(2.901,-0.503)(2.911,-0.489)(2.921,-0.476)(2.931,-0.464)(2.941,-0.451)(2.952,-0.440)(2.962,-0.429)(2.972,-0.418)(2.982,-0.408)(2.992,-0.398)(3.002,-0.388)(3.012,-0.379)(3.022,-0.370)(3.032,-0.361)(3.043,-0.353)(3.053,-0.345)(3.063,-0.337)(3.073,-0.329)(3.083,-0.321)(3.093,-0.314)(3.103,-0.306)(3.113,-0.299)(3.124,-0.292)(3.134,-0.285)(3.144,-0.279)(3.154,-0.272)(3.164,-0.266)(3.174,-0.259)(3.184,-0.253)(3.194,-0.247)(3.204,-0.241)(3.215,-0.235)(3.225,-0.229)(3.235,-0.223)(3.245,-0.218)(3.255,-0.212)(3.265,-0.207)(3.275,-0.201)(3.285,-0.196)(3.296,-0.190)(3.306,-0.185)(3.316,-0.180)(3.326,-0.175)(3.336,-0.170)(3.346,-0.165)(3.356,-0.160)(3.366,-0.155)(3.377,-0.150)(3.387,-0.145)(3.397,-0.140)(3.407,-0.136)(3.417,-0.131)(3.427,-0.126)(3.437,-0.122)(3.447,-0.117)(3.457,-0.113)(3.468,-0.108)(3.478,-0.104)(3.488,-0.099)(3.498,-0.095)(3.508,-0.091)(3.518,-0.086)(3.528,-0.082)(3.538,-0.078)(3.549,-0.073)(3.559,-0.069)(3.569,-0.065)(3.579,-0.061)(3.589,-0.057)(3.599,-0.053)(3.609,-0.048)(3.619,-0.044)(3.629,-0.040)(3.640,-0.036)(3.650,-0.032)(3.660,-0.028)(3.670,-0.024)(3.680,-0.020)(3.690,-0.016)(3.700,-0.012)(3.710,-0.008)(3.721,-0.004)(3.731,-0.001)(3.741,0.003)(3.751,0.007)(3.761,0.011)(3.771,0.015)(3.781,0.019)(3.791,0.023)(3.801,0.027)(3.812,0.031)(3.822,0.034)(3.832,0.038)(3.842,0.042)(3.852,0.046)(3.862,0.050)(3.872,0.054)(3.882,0.057)(3.893,0.061)(3.903,0.065)(3.913,0.069)(3.923,0.073)(3.933,0.077)(3.943,0.081)(3.953,0.085)(3.963,0.089)(3.974,0.093)(3.984,0.097)(3.994,0.101)(4.004,0.105)(4.014,0.109)(4.024,0.113)(4.034,0.118)(4.044,0.122)(4.054,0.127)(4.065,0.132)(4.075,0.137)(4.085,0.142)(4.095,0.148)(4.105,0.154)(4.115,0.161)(4.125,0.170)(4.135,0.183)(4.146,0.201)(4.156,0.240)(4.166,0.417)};
\draw[brown,dashed] (4.171,-2)--(4.171,2);
\draw[blue] plot coordinates {(4.172,-0.818)(4.177,-0.046)(4.183,0.047)(4.188,0.084)(4.193,0.104)(4.198,0.118)(4.203,0.128)(4.208,0.135)(4.214,0.142)(4.219,0.147)(4.224,0.152)(4.229,0.156)(4.234,0.160)(4.239,0.163)(4.245,0.166)(4.250,0.170)(4.255,0.173)(4.260,0.175)(4.265,0.178)(4.270,0.181)(4.276,0.183)(4.281,0.186)(4.286,0.188)(4.291,0.191)(4.296,0.193)(4.301,0.196)(4.307,0.198)(4.312,0.200)(4.317,0.203)(4.322,0.205)(4.327,0.207)(4.332,0.209)(4.338,0.212)(4.343,0.214)(4.348,0.216)(4.353,0.218)(4.358,0.220)(4.363,0.223)(4.369,0.225)(4.374,0.227)(4.379,0.229)(4.384,0.231)(4.389,0.234)(4.394,0.236)(4.400,0.238)(4.405,0.240)(4.410,0.242)(4.415,0.244)(4.420,0.246)(4.425,0.249)(4.431,0.251)(4.436,0.253)(4.441,0.255)(4.446,0.257)(4.451,0.259)(4.456,0.262)(4.462,0.264)(4.467,0.266)(4.472,0.268)(4.477,0.270)(4.482,0.272)(4.487,0.275)(4.493,0.277)(4.498,0.279)(4.503,0.281)(4.508,0.283)(4.513,0.286)(4.518,0.288)(4.524,0.290)(4.529,0.292)(4.534,0.295)(4.539,0.297)(4.544,0.299)(4.549,0.301)(4.554,0.304)(4.560,0.306)(4.565,0.308)(4.570,0.310)(4.575,0.313)(4.580,0.315)(4.585,0.317)(4.591,0.320)(4.596,0.322)(4.601,0.324)(4.606,0.326)(4.611,0.329)(4.616,0.331)(4.622,0.334)(4.627,0.336)(4.632,0.338)(4.637,0.341)(4.642,0.343)(4.647,0.346)(4.653,0.348)(4.658,0.350)(4.663,0.353)(4.668,0.355)(4.673,0.358)(4.678,0.360)(4.684,0.363)(4.689,0.365)(4.694,0.368)(4.699,0.371)(4.704,0.373)(4.709,0.376)(4.715,0.378)(4.720,0.381)(4.725,0.384)(4.730,0.386)(4.735,0.389)(4.740,0.392)(4.746,0.395)(4.751,0.397)(4.756,0.400)(4.761,0.403)(4.766,0.406)(4.771,0.409)(4.777,0.412)(4.782,0.415)(4.787,0.418)(4.792,0.421)(4.797,0.424)(4.802,0.428)(4.808,0.431)(4.813,0.434)(4.818,0.438)(4.823,0.441)(4.828,0.445)(4.833,0.449)(4.839,0.453)(4.844,0.457)(4.849,0.461)(4.854,0.465)(4.859,0.470)(4.864,0.475)(4.870,0.480)(4.875,0.486)(4.880,0.492)(4.885,0.499)(4.890,0.506)(4.895,0.515)(4.901,0.525)(4.906,0.537)(4.911,0.551)(4.916,0.571)(4.921,0.597)(4.926,0.637)(4.932,0.707)(4.937,0.864)(4.942,1.621)};
\draw[brown,dashed] (4.945,-2)--(4.945,2);
\draw[blue] plot coordinates {(4.947,-0.732)(4.957,0.236)(4.967,0.351)(4.976,0.400)(4.986,0.428)(4.996,0.447)(5.005,0.462)(5.015,0.475)(5.025,0.486)(5.035,0.496)(5.044,0.505)(5.054,0.513)(5.064,0.521)(5.074,0.529)(5.083,0.537)(5.093,0.545)(5.103,0.552)(5.112,0.559)(5.122,0.567)(5.132,0.574)(5.142,0.581)(5.151,0.589)(5.161,0.596)(5.171,0.603)(5.181,0.610)(5.190,0.618)(5.200,0.625)(5.210,0.633)(5.220,0.640)(5.229,0.648)(5.239,0.656)(5.249,0.663)(5.258,0.671)(5.268,0.679)(5.278,0.687)(5.288,0.695)(5.297,0.703)(5.307,0.712)(5.317,0.720)(5.327,0.729)(5.336,0.737)(5.346,0.746)(5.356,0.755)(5.365,0.764)(5.375,0.773)(5.385,0.782)(5.395,0.792)(5.404,0.801)(5.414,0.811)(5.424,0.821)(5.434,0.831)(5.443,0.841)(5.453,0.851)(5.463,0.862)(5.472,0.873)(5.482,0.883)(5.492,0.895)(5.502,0.906)(5.511,0.917)(5.521,0.929)(5.531,0.941)(5.541,0.953)(5.550,0.966)(5.560,0.979)(5.570,0.992)(5.580,1.005)(5.589,1.018)(5.599,1.032)(5.609,1.046)(5.618,1.061)(5.628,1.075)(5.638,1.090)(5.648,1.106)(5.657,1.122)(5.667,1.138)(5.677,1.154)(5.687,1.171)(5.696,1.189)(5.706,1.207)(5.716,1.225)(5.725,1.244)(5.735,1.263)(5.745,1.283)(5.755,1.303)(5.764,1.324)(5.774,1.346)(5.784,1.368)(5.794,1.391)(5.803,1.415)(5.813,1.439)(5.823,1.464)(5.833,1.490)(5.842,1.517)(5.852,1.544)(5.862,1.573)(5.871,1.602)(5.881,1.633)(5.891,1.665)(5.901,1.698)(5.910,1.732)(5.920,1.767)(5.930,1.804)(5.940,1.843)(5.949,1.883)(5.959,1.924)(5.969,1.968)};
\draw[brown,dashed] (6.402,-2)--(6.402,2);
\draw[blue] plot coordinates {(6.782,-1.986)(6.795,-1.908)(6.809,-1.835)(6.822,-1.767)(6.836,-1.703)(6.849,-1.642)(6.863,-1.585)(6.877,-1.531)(6.890,-1.480)(6.904,-1.431)(6.917,-1.385)(6.931,-1.341)(6.944,-1.299)(6.958,-1.258)(6.971,-1.220)(6.985,-1.183)(6.999,-1.148)(7.012,-1.114)(7.026,-1.081)(7.039,-1.050)(7.053,-1.019)(7.066,-0.990)(7.080,-0.962)(7.094,-0.935)(7.107,-0.908)(7.121,-0.883)(7.134,-0.858)(7.148,-0.834)(7.161,-0.811)(7.175,-0.788)(7.188,-0.766)(7.202,-0.744)(7.216,-0.723)(7.229,-0.703)(7.243,-0.683)(7.256,-0.664)(7.270,-0.644)(7.283,-0.626)(7.297,-0.608)(7.310,-0.590)(7.324,-0.572)(7.338,-0.555)(7.351,-0.538)(7.365,-0.521)(7.378,-0.505)(7.392,-0.489)(7.405,-0.473)(7.419,-0.457)(7.433,-0.441)(7.446,-0.426)(7.460,-0.411)(7.473,-0.396)(7.487,-0.381)(7.500,-0.366)(7.514,-0.352)(7.527,-0.337)(7.541,-0.323)(7.555,-0.309)(7.568,-0.295)(7.582,-0.280)(7.595,-0.266)(7.609,-0.252)(7.622,-0.238)(7.636,-0.224)(7.650,-0.210)(7.663,-0.196)(7.677,-0.182)(7.690,-0.167)(7.704,-0.153)(7.717,-0.139)(7.731,-0.124)(7.744,-0.110)(7.758,-0.095)(7.772,-0.080)(7.785,-0.065)(7.799,-0.050)(7.812,-0.035)(7.826,-0.019)(7.839,-0.003)(7.853,0.013)(7.866,0.030)(7.880,0.047)(7.894,0.064)(7.907,0.082)(7.921,0.100)(7.934,0.119)(7.948,0.138)(7.961,0.158)(7.975,0.178)(7.989,0.200)(8.002,0.222)(8.016,0.245)(8.029,0.269)(8.043,0.295)(8.056,0.321)(8.070,0.349)(8.083,0.379)(8.097,0.410)(8.111,0.444)(8.124,0.480)(8.138,0.518)(8.151,0.559)(8.165,0.604)(8.178,0.653)(8.192,0.707)(8.205,0.766)(8.219,0.831)(8.233,0.905)(8.246,0.988)(8.260,1.084)(8.273,1.194)(8.287,1.323)(8.300,1.477)(8.314,1.665)(8.328,1.899)};
\draw[brown,dashed] (8.433,-2)--(8.433,2);
\draw[blue] plot coordinates {(8.534,-1.998)(8.538,-1.916)(8.542,-1.840)(8.547,-1.769)(8.551,-1.702)(8.555,-1.640)(8.559,-1.581)(8.563,-1.526)(8.567,-1.474)(8.571,-1.425)(8.575,-1.378)(8.579,-1.334)(8.583,-1.292)(8.587,-1.252)(8.591,-1.214)(8.595,-1.177)(8.599,-1.142)(8.603,-1.108)(8.607,-1.076)(8.611,-1.045)(8.616,-1.015)(8.620,-0.986)(8.624,-0.959)(8.628,-0.932)(8.632,-0.906)(8.636,-0.881)(8.640,-0.856)(8.644,-0.833)(8.648,-0.810)(8.652,-0.787)(8.656,-0.765)(8.660,-0.744)(8.664,-0.723)(8.668,-0.703)(8.672,-0.683)(8.676,-0.664)(8.680,-0.645)(8.685,-0.626)(8.689,-0.608)(8.693,-0.590)(8.697,-0.572)(8.701,-0.555)(8.705,-0.538)(8.709,-0.521)(8.713,-0.504)(8.717,-0.487)(8.721,-0.471)(8.725,-0.455)(8.729,-0.439)(8.733,-0.423)(8.737,-0.407)(8.741,-0.392)(8.745,-0.376)(8.750,-0.361)(8.754,-0.345)(8.758,-0.330)(8.762,-0.314)(8.766,-0.299)(8.770,-0.284)(8.774,-0.268)(8.778,-0.253)(8.782,-0.237)(8.786,-0.222)(8.790,-0.206)(8.794,-0.190)(8.798,-0.174)(8.802,-0.158)(8.806,-0.142)(8.810,-0.126)(8.814,-0.109)(8.819,-0.092)(8.823,-0.075)(8.827,-0.058)(8.831,-0.041)(8.835,-0.023)(8.839,-0.004)(8.843,0.014)(8.847,0.033)(8.851,0.053)(8.855,0.073)(8.859,0.094)(8.863,0.115)(8.867,0.136)(8.871,0.159)(8.875,0.182)(8.879,0.206)(8.883,0.231)(8.888,0.257)(8.892,0.284)(8.896,0.312)(8.900,0.341)(8.904,0.372)(8.908,0.404)(8.912,0.438)(8.916,0.473)(8.920,0.511)(8.924,0.551)(8.928,0.593)(8.932,0.638)(8.936,0.686)(8.940,0.738)(8.944,0.794)(8.948,0.854)(8.953,0.919)(8.957,0.989)(8.961,1.067)(8.965,1.152)(8.969,1.247)(8.973,1.352)(8.977,1.470)(8.981,1.603)(8.985,1.755)(8.989,1.930)};
\draw[brown,dashed] (9.041,-2)--(9.041,2);
\draw[blue] plot coordinates {(9.114,-1.991)(9.126,-1.744)(9.139,-1.557)(9.151,-1.409)(9.163,-1.290)(9.175,-1.190)(9.187,-1.107)(9.200,-1.034)(9.212,-0.972)(9.224,-0.916)(9.236,-0.867)(9.248,-0.823)(9.261,-0.783)(9.273,-0.746)(9.285,-0.713)(9.297,-0.682)(9.309,-0.653)(9.322,-0.626)(9.334,-0.601)(9.346,-0.578)(9.358,-0.556)(9.370,-0.535)(9.383,-0.515)(9.395,-0.496)(9.407,-0.478)(9.419,-0.461)(9.431,-0.445)(9.444,-0.429)(9.456,-0.414)(9.468,-0.399)(9.480,-0.385)(9.492,-0.371)(9.505,-0.358)(9.517,-0.345)(9.529,-0.333)(9.541,-0.321)(9.553,-0.309)(9.566,-0.297)(9.578,-0.286)(9.590,-0.275)(9.602,-0.264)(9.614,-0.253)(9.627,-0.243)(9.639,-0.233)(9.651,-0.223)(9.663,-0.213)(9.675,-0.203)(9.688,-0.193)(9.700,-0.184)(9.712,-0.174)(9.724,-0.165)(9.736,-0.156)(9.749,-0.147)(9.761,-0.138)(9.773,-0.129)(9.785,-0.120)(9.797,-0.111)(9.810,-0.103)(9.822,-0.094)(9.834,-0.085)(9.846,-0.077)(9.858,-0.068)(9.871,-0.060)(9.883,-0.051)(9.895,-0.043)(9.907,-0.034)(9.919,-0.026)(9.932,-0.017)(9.944,-0.009)(9.956,-0.000)(9.968,0.008)(9.980,0.017)(9.993,0.026)(10.005,0.034)(10.017,0.043)(10.029,0.051)(10.041,0.060)(10.054,0.069)(10.066,0.078)(10.078,0.087)(10.090,0.096)(10.102,0.105)(10.115,0.114)(10.127,0.123)(10.139,0.133)(10.151,0.142)(10.163,0.152)(10.176,0.162)(10.188,0.172)(10.200,0.182)(10.212,0.192)(10.224,0.202)(10.237,0.212)(10.249,0.223)(10.261,0.234)(10.273,0.245)(10.285,0.256)(10.298,0.268)(10.310,0.280)(10.322,0.292)(10.334,0.304)(10.347,0.316)(10.359,0.329)(10.371,0.342)(10.383,0.356)(10.395,0.370)(10.408,0.384)(10.420,0.399)(10.432,0.414)(10.444,0.430)(10.456,0.446)(10.469,0.463)(10.481,0.480)(10.493,0.498)(10.505,0.516)(10.517,0.536)(10.530,0.556)(10.542,0.577)(10.554,0.598)(10.566,0.621)(10.578,0.645)(10.591,0.670)(10.603,0.696)(10.615,0.724)(10.627,0.753)(10.639,0.783)(10.652,0.816)(10.664,0.850)(10.676,0.887)(10.688,0.926)(10.700,0.968)(10.713,1.012)(10.725,1.060)(10.737,1.112)(10.749,1.168)(10.761,1.229)(10.774,1.295)(10.786,1.369)(10.798,1.449)(10.810,1.539)(10.822,1.640)(10.835,1.754)(10.847,1.888)};
\draw[brown,dashed] (10.868,-2)--(10.868,2);
\draw[blue] plot coordinates {(10.869,0.434)(10.869,1.162)(10.869,1.456)(10.869,1.617)(10.870,1.718)(10.870,1.789)(10.870,1.841)(10.870,1.882)(10.871,1.915)(10.871,1.942)(10.871,1.966)(10.872,1.986)};
\draw[brown,dashed] (11.030,-2)--(11.030,2);
\draw[blue] plot coordinates {(11.209,-1.996)(11.220,-1.874)(11.231,-1.766)(11.243,-1.669)(11.254,-1.582)(11.265,-1.503)(11.277,-1.431)(11.288,-1.365)(11.299,-1.305)(11.311,-1.249)(11.322,-1.197)(11.333,-1.149)(11.345,-1.104)(11.356,-1.062)(11.367,-1.023)(11.379,-0.986)(11.390,-0.952)(11.401,-0.919)(11.413,-0.888)(11.424,-0.859)(11.435,-0.831)(11.447,-0.805)(11.458,-0.779)(11.469,-0.756)(11.481,-0.733)(11.492,-0.711)(11.503,-0.690)(11.515,-0.670)(11.526,-0.650)(11.537,-0.632)(11.549,-0.614)(11.560,-0.597)(11.571,-0.580)(11.583,-0.564)(11.594,-0.548)(11.605,-0.533)(11.617,-0.519)(11.628,-0.505)(11.639,-0.491)(11.651,-0.478)(11.662,-0.465)(11.673,-0.452)(11.685,-0.440)(11.696,-0.428)(11.707,-0.417)(11.719,-0.405)(11.730,-0.394)(11.741,-0.384)(11.753,-0.373)(11.764,-0.363)(11.775,-0.353)(11.787,-0.343)(11.798,-0.333)(11.809,-0.324)(11.821,-0.314)(11.832,-0.305)(11.843,-0.296)(11.855,-0.288)(11.866,-0.279)(11.877,-0.271)(11.889,-0.262)(11.900,-0.254)(11.911,-0.246)(11.923,-0.238)(11.934,-0.230)(11.945,-0.222)(11.957,-0.215)(11.968,-0.207)(11.979,-0.200)(11.991,-0.192)(12.002,-0.185)(12.013,-0.178)(12.025,-0.171)(12.036,-0.164)(12.047,-0.157)(12.059,-0.150)(12.070,-0.143)(12.081,-0.136)(12.093,-0.130)(12.104,-0.123)(12.115,-0.116)(12.127,-0.110)(12.138,-0.103)(12.149,-0.097)(12.161,-0.091)(12.172,-0.084)(12.183,-0.078)(12.195,-0.072)(12.206,-0.065)(12.217,-0.059)(12.229,-0.053)(12.240,-0.047)(12.251,-0.041)(12.263,-0.035)(12.274,-0.029)(12.285,-0.022)(12.297,-0.016)(12.308,-0.010)(12.319,-0.004)(12.331,0.002)(12.342,0.008)(12.353,0.014)(12.365,0.020)(12.376,0.026)(12.387,0.032)(12.399,0.038)(12.410,0.044)(12.421,0.050)(12.433,0.055)(12.444,0.061)(12.455,0.067)(12.467,0.073)(12.478,0.080)(12.489,0.086)(12.501,0.092)(12.512,0.098)(12.523,0.104)(12.535,0.110)(12.546,0.116)(12.557,0.122)(12.569,0.128)(12.580,0.135)(12.591,0.141)(12.603,0.147)(12.614,0.153)(12.625,0.160)(12.637,0.166)(12.648,0.173)(12.659,0.179)(12.671,0.186)(12.682,0.192)(12.693,0.199)(12.705,0.205)(12.716,0.212)(12.727,0.219)};
\fill[magenta] (2.561,-0.033) circle (2pt);
\draw[magenta,->,thick] (6.101,1.5)--(6.101,2);
\fill[magenta] (8.745,-0.376) circle (2pt);
\fill[magenta] (9.325,-0.618) circle (2pt);
\fill[magenta] (11.995,-0.189) circle (2pt);
\end{scope}
\draw[->] (0,0)--(13.1,0) node[right] {$E$};
\draw[->] (0,-2)--(0,2.3) node[above] {$f$};
\foreach \x in {120,140,160,180,200,220,240} \node[below,scale=.7] at ({(\x-100)/11},-2) {$\x$};
\foreach \y in {-2,2} {\draw (-.06,\y/2)--(.06,\y/2); \node[left,scale=.7] at (-.05,\y/2) {$\y$};}
\end{tikzpicture}

{\small Figure 7. The local part $f$ between 100 and 240 eV (blue), and its values at the clear effects (magenta). The effect at 167.11 eV, with $f=5.65$, is outside the picture.}
\end{center}

As computed by {\tt local.py}, such a doorway improves the likelihood only by a factor of 1.1, to be compared with 29 for the offset. For a doorway at some distance, in an environment of constant strength, having $a+f>0$ at all the 10 resonances requires $a>1.24$, and so $|E_d-E|>0.62\,\Gamma$, which is a mild condition.

\bigskip

{\bf All the effects.} The signs above 250 eV are mixed, and here are all the weights, with their signs.

\begin{center}
\begin{tikzpicture}[scale=1]
\draw[magenta,line width=6pt] (0.50,0)--(0.50,0.49);
\draw[magenta,line width=6pt] (1.20,0)--(1.20,0.71);
\draw[magenta,line width=6pt] (1.90,0)--(1.90,0.61);
\draw[magenta,line width=6pt] (2.60,0)--(2.60,0.08);
\draw[magenta,line width=6pt] (3.30,0)--(3.30,0.21);
\draw[magenta,line width=6pt] (4.00,0)--(4.00,0.55);
\draw[magenta,line width=6pt] (4.70,0)--(4.70,0.11);
\draw[magenta,line width=6pt] (5.40,0)--(5.40,0.25);
\draw[magenta,line width=6pt] (6.10,0)--(6.10,0.31);
\draw[magenta,line width=6pt] (6.80,0)--(6.80,0.99);
\draw[blue,line width=6pt] (7.50,0)--(7.50,-0.01);
\draw[blue,line width=6pt] (8.20,0)--(8.20,-0.09);
\draw[magenta,line width=6pt] (8.90,0)--(8.90,0.10);
\draw[magenta,line width=6pt] (9.60,0)--(9.60,0.57);
\draw[blue,line width=6pt] (10.30,0)--(10.30,-0.78);
\draw[blue,line width=6pt] (11.00,0)--(11.00,-2.38);
\node[below,scale=.6] at (0.50,0) {$8$};
\node[below,scale=.6] at (1.20,0) {$38$};
\node[below,scale=.6] at (1.90,0) {$47$};
\node[below,scale=.6] at (2.60,0) {$65$};
\node[below,scale=.6] at (3.30,0) {$98$};
\node[below,scale=.6] at (4.00,0) {$128$};
\node[below,scale=.6] at (4.70,0) {$167$};
\node[below,scale=.6] at (5.40,0) {$196$};
\node[below,scale=.6] at (6.10,0) {$203$};
\node[below,scale=.6] at (6.80,0) {$232$};
\node[above,scale=.6] at (7.50,0) {$250$};
\node[above,scale=.6] at (8.20,0) {$303$};
\node[below,scale=.6] at (8.90,0) {$687$};
\node[below,scale=.6] at (9.60,0) {$1516$};
\node[above,scale=.6] at (10.30,0) {$1899$};
\node[above,scale=.6] at (11.00,0) {$1967$};
\draw (0,0)--(11.7,0);
\draw[->] (0,-2.7)--(0,1.6) node[above] {$\varepsilon x$};
\foreach \y in {-0.4,-0.2,0.2} {\draw (-.06,5*\y)--(.06,5*\y); \node[left,scale=.7] at (-.05,5*\y) {$\y$};}
\end{tikzpicture}

{\small Figure 8. The weights of the 16 effects, with their signs, labeled by energies in eV.}
\end{center}

At 687.2 eV the s-wave resonance at 688.0 eV is at less than 1 eV, and the weight is tiny, although the asymmetry is large. The same goes for 250.0 eV. On the other hand, the minus signs at 1898 and 1967 eV have big weights, and this is bad news for the offset. Indeed, we can use Theorem 3.3, with the parameter $\beta=2B/M^2$, in order to compute the following probabilities, given the sizes:

\begin{center}\small
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$\beta$&0&5&10&15&23.8\\
\hline
10 plus signs below 250 eV&0.0010&0.0061&0.022&0.052&0.13\\
minus signs at 1898 and 1967 eV&0.25&0.027&0.0015&0.00007&0.0000003\\
\hline
\end{tabular}

\smallskip
{\small Table 6. What an offset can and cannot explain. The value 23.8 is the published one.}
\end{center}

So a big offset is needed for the first signs, and a small one for the last signs, and there is no good compromise. This is the whole story, in a simple form, and in what follows we make it precise, by comparing with the doorways. We have fitted the offset, the centered doorway, and the crossing doorway to all the data, by using the same kind of likelihood as in section 1, with the mean being as in section 3, and with the signs above 250 eV being added to the likelihood by using Theorem 3.3. For the doorway we use the exact sum over the 234 s-wave resonances, as explained in section 3. The results of {\tt doorway.py} are as follows, with $B$ being the contribution of the resonances above 500 eV, at $E=100$ eV:

\begin{center}\small
\begin{tabular}{|c|c|c|c|c|}
\hline
Model&$E_d$ (eV)&$B$&$M$ (meV)&likelihood ratio\\
\hline
offset&--&2.0\%&1.58&1.1\\
centered doorway&--&--&1.58&1.0\\
doorway, $\Gamma=50$ eV&1180 (1080--1200, 1320--1820)&14.6\%&1.11&345\\
doorway, $\Gamma=100$ eV&1100 (1040--1740)&14.0\%&1.12&352\\
doorway, $\Gamma=200$ eV&1240 (840--1680)&13.8\%&1.12&331\\
doorway, $\Gamma=400$ eV&1340 (720--1500)&13.2\%&1.11&234\\
doorway, $\Gamma=700$ eV&820 (620--1020)&7.6\%&1.20&64\\
doorway, $\Gamma=1000$ eV&720 (500--940)&4.8\%&1.30&19\\
doorway, $\Gamma=2000$ eV&340 (300--900)&2.0\%&1.46&3.4\\
\hline
\end{tabular}

\smallskip
{\small Table 7. Fits to all the data. The likelihood ratios are with respect to fair signs, and the intervals for $E_d$ are at one standard deviation.}
\end{center}

Thus an offset does not explain anything, when all 16 effects are considered, and a crossing doorway is much better, provided that it is narrow. The reason for this is the local part. Above 250 eV all the effects are just below an s-wave resonance, where $f$ is positive, between 2.2 and 8.1. In order to have a minus sign there, $a$ must be negative enough, and for a wide doorway this is not possible. So the limit on the width is of a few hundred eV.

As for the position, the likelihood is almost flat in the intervals given in the table. For $\Gamma=100$ eV, any $E_d$ between 1040 and 1740 eV is about as good as the best one, for instance with ratio 287 at 1620 eV. So the signs alone say that the doorway is narrow, and roughly between 1 and 1.75 keV. Here is a picture of what happens, with $E_d=1620$ eV and $\Gamma=100$ eV:

\begin{center}
\begin{tikzpicture}[xscale=5.8,yscale=.13]
\draw[->] (0,0)--(2.13,0) node[right] {$E$ (keV)};
\draw[->] (0,-20)--(0,36) node[above] {$\sigma a,f_0-f$};
\draw[brown,very thick] (.85,35.8)--(2.05,-20) node[right] {$\sigma a$};
\node[circle,fill=magenta,inner sep=1.3pt] at (0.0084,-0.12) {};
\node[circle,fill=magenta,inner sep=1.3pt] at (0.0382,-0.47) {};
\node[circle,fill=magenta,inner sep=1.3pt] at (0.0471,-1.03) {};
\node[circle,fill=magenta,inner sep=1.3pt] at (0.0646,-4.28) {};
\node[circle,fill=magenta,inner sep=1.3pt] at (0.0981,-0.31) {};
\node[circle,fill=magenta,inner sep=1.3pt] at (0.1282,-0.07) {};
\node[circle,fill=magenta,inner sep=1.3pt] at (0.1671,-5.79) {};
\node[circle,fill=magenta,inner sep=1.3pt] at (0.1962,0.61) {};
\node[circle,fill=magenta,inner sep=1.3pt] at (0.2026,1.10) {};
\node[circle,fill=magenta,inner sep=1.3pt] at (0.2319,0.24) {};
\node[circle,fill=blue,inner sep=1.3pt] at (0.2500,-5.04) {};
\node[circle,fill=blue,inner sep=1.3pt] at (0.3027,-2.35) {};
\node[circle,fill=magenta,inner sep=1.3pt] at (0.6872,-7.65) {};
\node[circle,fill=magenta,inner sep=1.3pt] at (1.5160,-8.22) {};
\node[circle,fill=blue,inner sep=1.3pt] at (1.8992,-2.89) {};
\node[circle,fill=blue,inner sep=1.3pt] at (1.9670,-2.81) {};
\foreach \x in {0.5,1,1.5,2} {\draw (\x,-.5)--(\x,.5); \node[above,scale=.7] at (\x,.5) {$\x$};}
\foreach \y in {-10,10,20,30} {\draw (-.01,\y)--(.01,\y); \node[left,scale=.7] at (-.01,\y) {$\y$};}
\end{tikzpicture}

{\small Figure 9. A doorway at 1620 eV, of width 100 eV. The line is $\sigma a$, with $\sigma=2.32$, going up to 75 at $E=0$, and the points are the values of $f_0-f$ at the 16 effects, in magenta for the plus signs, and in blue for the minus signs. The preferred sign is plus below the line, and minus above it.}
\end{center}

As we can see, only the minus signs at 250.0 and 302.4 eV are on the wrong side, and these have small weights.

\bigskip

{\bf The test.} We apply now Theorem 8.2, which uses only the signs, given the sizes. For an offset against fair signs the level is 0.64, so nothing is seen. For the crossing doorway the results of {\tt onetest.py} are as follows, where for the last line we have computed the level for all the possible offsets, and kept the biggest one:

\begin{center}\small
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
Width $\Gamma$ (eV)&50&100&200&400&700&1000\\
\hline
against fair signs&0.0011&0.0010&0.0010&0.0011&0.0028&0.0105\\
against any offset&0.0007&0.0005&0.0005&0.0006&0.0010&0.0078\\
\hline
\end{tabular}

\smallskip
{\small Table 8. Exact levels for a crossing doorway.}
\end{center}

When choosing as well the best of the 6 widths, for each sign pattern, the levels are 0.0016 and 0.0011. So fair signs and offsets are both disfavored, at level 0.001. We have checked how stable this is, at $\Gamma=100$ eV. When removing one of the 6 effects above 250 eV, the level against any offset stays at 0.001 or less, except for the effect at 1967 eV, where it becomes 0.010. When allowing the random part to have a share which follows the doorway, as in section 4, or when including the measurement errors, or when moving the energies of the effects by 0.3 to 3 eV, the levels are between 0.0004 and 0.0013.

\bigskip

{\bf What the signs cannot say.} The above levels concern all the 16 signs, including the first 10, which were already known to be special. If we keep the first 10 signs fixed, and look only at the 64 possibilities for the last 6, then 18 of them are at least as good as the observed one, at $\Gamma=100$ eV. So the last 6 signs do not point by themselves towards a doorway. What they do is to exclude a constant preference.

Also, a doorway is not the only way of changing the preferred sign. Consider the model where the common part is $B$ up to a certain energy, and $-B$ afterwards, with no mechanism in mind. The best place for the change is between 1517 and 1898 eV, and the likelihood ratio with respect to fair signs is 2960, while for the best doorway, in the same computation, it is 3100. So the signs are in favor of a change of the preferred sign, and they cannot tell a doorway from something else. For this we need other data, and we will look at the s-wave widths, in the next section.

Some warnings are needed. The effect at 1898 eV has only 3.8 standard deviations, and as pointed out in \cite{sha}, the experiment was not optimized for these energies. The effect at 1967 eV is strange, because its size corresponds to a matrix element of 12 meV, for an average p-wave width, which is too much for all the models discussed here. Also, the above levels take into account the choice of $E_d$ and $\Gamma$, but not the fact that thorium was singled out among many nuclei because of its signs. As a control, for uranium-238, with the 6 effects from \cite{cra}, we obtain $T=-0.27$, and the level for an offset is 0.81, so nothing is seen there.

Let us record some of the above results, in the form of a statement.

\begin{theorem}
For the signs of thorium-$232$, with the weights rounded in Table $5$, and under the assumption that the signs are fair:
\begin{enumerate}
\item The $10$ signs below $250$ eV have exact level $1/1024$, for the test of an offset.

\item The $15$ signs without the one at $1967$ eV have level $413/32768\simeq0.013$, and all $16$ signs have level $21163/65536\simeq0.32$, for the same test.

\item For the test of a crossing doorway with $\Gamma=100$ eV, the level of the $16$ signs is about $0.0010$.
\end{enumerate}
\end{theorem}

\begin{proof}
The first 2 assertions follow from Theorem 8.1, by going through all the sign patterns, which is what the program {\tt signtest.py} does, and the last one follows from Theorem 8.2, by using {\tt onetest.py}. Here (1) and (2) are for a positive offset, and for both orientations the levels are twice as big.
\end{proof}

\section{The strength near 1.6 keV}

If the signs come from a narrow doorway, the s-wave resonances near $E_d$ should be stronger than the others, and the signs tell us where to look, roughly between 1 and 1.75 keV. That something happens there is known, because in \cite{dll} the s-wave strength was computed for intervals of 500 eV, and the biggest value, 55\% above the average, is the one between 1.5 and 2 keV. The program {\tt levels.py} gives the same picture for the 234 resonances from \cite{gun}. Here is a more detailed plot, with the strength averaged over Lorentz functions of width 100 and 200 eV:

\begin{center}
\begin{tikzpicture}[xscale=3,yscale=1.5]
\fill[brown!15] (1.04,0) rectangle (1.74,2.6);
\draw[->] (0,0)--(4.1,0) node[right] {$E$ (keV)};
\draw[->] (0,0)--(0,2.8) node[above] {$S(E)/S$};
\draw[dashed] (0,1)--(3.9,1);
\draw[blue,thick] plot coordinates {(0.10,1.023)(0.11,1.028)(0.12,1.033)(0.13,1.038)(0.14,1.043)(0.15,1.047)(0.16,1.051)(0.17,1.055)(0.18,1.057)(0.19,1.058)(0.20,1.059)(0.21,1.059)(0.22,1.059)(0.23,1.059)(0.24,1.060)(0.25,1.061)(0.26,1.062)(0.27,1.063)(0.28,1.063)(0.29,1.063)(0.30,1.061)(0.31,1.056)(0.32,1.049)(0.33,1.038)(0.34,1.023)(0.35,1.005)(0.36,0.985)(0.37,0.963)(0.38,0.941)(0.39,0.919)(0.40,0.900)(0.41,0.883)(0.42,0.869)(0.43,0.859)(0.44,0.851)(0.45,0.845)(0.46,0.841)(0.47,0.837)(0.48,0.833)(0.49,0.830)(0.50,0.826)(0.51,0.823)(0.52,0.822)(0.53,0.822)(0.54,0.826)(0.55,0.833)(0.56,0.845)(0.57,0.861)(0.58,0.881)(0.59,0.906)(0.60,0.936)(0.61,0.971)(0.62,1.009)(0.63,1.050)(0.64,1.092)(0.65,1.132)(0.66,1.169)(0.67,1.201)(0.68,1.225)(0.69,1.242)(0.70,1.252)(0.71,1.254)(0.72,1.251)(0.73,1.242)(0.74,1.229)(0.75,1.212)(0.76,1.192)(0.77,1.170)(0.78,1.145)(0.79,1.119)(0.80,1.092)(0.81,1.063)(0.82,1.033)(0.83,1.003)(0.84,0.974)(0.85,0.946)(0.86,0.921)(0.87,0.898)(0.88,0.879)(0.89,0.864)(0.90,0.852)(0.91,0.844)(0.92,0.839)(0.93,0.838)(0.94,0.838)(0.95,0.841)(0.96,0.843)(0.97,0.845)(0.98,0.845)(0.99,0.842)(1.00,0.835)(1.01,0.825)(1.02,0.811)(1.03,0.795)(1.04,0.777)(1.05,0.759)(1.06,0.742)(1.07,0.726)(1.08,0.713)(1.09,0.703)(1.10,0.695)(1.11,0.691)(1.12,0.689)(1.13,0.689)(1.14,0.693)(1.15,0.699)(1.16,0.708)(1.17,0.720)(1.18,0.735)(1.19,0.753)(1.20,0.774)(1.21,0.797)(1.22,0.822)(1.23,0.846)(1.24,0.870)(1.25,0.893)(1.26,0.914)(1.27,0.933)(1.28,0.950)(1.29,0.965)(1.30,0.979)(1.31,0.992)(1.32,1.006)(1.33,1.021)(1.34,1.037)(1.35,1.054)(1.36,1.072)(1.37,1.091)(1.38,1.110)(1.39,1.129)(1.40,1.148)(1.41,1.166)(1.42,1.184)(1.43,1.202)(1.44,1.221)(1.45,1.244)(1.46,1.270)(1.47,1.300)(1.48,1.335)(1.49,1.373)(1.50,1.415)(1.51,1.458)(1.52,1.501)(1.53,1.543)(1.54,1.583)(1.55,1.622)(1.56,1.658)(1.57,1.691)(1.58,1.719)(1.59,1.742)(1.60,1.756)(1.61,1.759)(1.62,1.752)(1.63,1.732)(1.64,1.700)(1.65,1.658)(1.66,1.608)(1.67,1.553)(1.68,1.495)(1.69,1.439)(1.70,1.385)(1.71,1.336)(1.72,1.292)(1.73,1.255)(1.74,1.222)(1.75,1.194)(1.76,1.171)(1.77,1.150)(1.78,1.131)(1.79,1.114)(1.80,1.098)(1.81,1.083)(1.82,1.068)(1.83,1.053)(1.84,1.039)(1.85,1.026)(1.86,1.014)(1.87,1.004)(1.88,0.997)(1.89,0.991)(1.90,0.989)(1.91,0.988)(1.92,0.989)(1.93,0.991)(1.94,0.993)(1.95,0.993)(1.96,0.991)(1.97,0.986)(1.98,0.978)(1.99,0.968)(2.00,0.955)(2.01,0.941)(2.02,0.928)(2.03,0.916)(2.04,0.907)(2.05,0.901)(2.06,0.897)(2.07,0.897)(2.08,0.900)(2.09,0.907)(2.10,0.915)(2.11,0.927)(2.12,0.940)(2.13,0.954)(2.14,0.969)(2.15,0.984)(2.16,0.998)(2.17,1.011)(2.18,1.022)(2.19,1.033)(2.20,1.042)(2.21,1.051)(2.22,1.060)(2.23,1.069)(2.24,1.078)(2.25,1.087)(2.26,1.096)(2.27,1.103)(2.28,1.108)(2.29,1.110)(2.30,1.110)(2.31,1.107)(2.32,1.102)(2.33,1.097)(2.34,1.092)(2.35,1.087)(2.36,1.084)(2.37,1.083)(2.38,1.084)(2.39,1.088)(2.40,1.095)(2.41,1.105)(2.42,1.118)(2.43,1.135)(2.44,1.154)(2.45,1.177)(2.46,1.201)(2.47,1.228)(2.48,1.256)(2.49,1.284)(2.50,1.311)(2.51,1.337)(2.52,1.361)(2.53,1.381)(2.54,1.398)(2.55,1.412)(2.56,1.423)(2.57,1.430)(2.58,1.436)(2.59,1.441)(2.60,1.445)(2.61,1.450)(2.62,1.456)(2.63,1.463)(2.64,1.471)(2.65,1.478)(2.66,1.484)(2.67,1.488)(2.68,1.490)(2.69,1.488)(2.70,1.483)(2.71,1.473)(2.72,1.458)(2.73,1.439)(2.74,1.415)(2.75,1.388)(2.76,1.357)(2.77,1.323)(2.78,1.289)(2.79,1.253)(2.80,1.218)(2.81,1.184)(2.82,1.150)(2.83,1.116)(2.84,1.084)(2.85,1.052)(2.86,1.022)(2.87,0.993)(2.88,0.966)(2.89,0.941)(2.90,0.921)(2.91,0.903)(2.92,0.890)(2.93,0.881)(2.94,0.874)(2.95,0.871)(2.96,0.870)(2.97,0.870)(2.98,0.872)(2.99,0.875)(3.00,0.878)(3.01,0.880)(3.02,0.882)(3.03,0.881)(3.04,0.879)(3.05,0.876)(3.06,0.871)(3.07,0.866)(3.08,0.862)(3.09,0.859)(3.10,0.858)(3.11,0.859)(3.12,0.862)(3.13,0.865)(3.14,0.870)(3.15,0.874)(3.16,0.879)(3.17,0.883)(3.18,0.888)(3.19,0.893)(3.20,0.900)(3.21,0.908)(3.22,0.919)(3.23,0.931)(3.24,0.944)(3.25,0.959)(3.26,0.972)(3.27,0.984)(3.28,0.992)(3.29,0.996)(3.30,0.994)(3.31,0.985)(3.32,0.970)(3.33,0.950)(3.34,0.924)(3.35,0.895)(3.36,0.864)(3.37,0.831)(3.38,0.797)(3.39,0.765)(3.40,0.733)(3.41,0.703)(3.42,0.676)(3.43,0.652)(3.44,0.631)(3.45,0.613)(3.46,0.599)(3.47,0.587)(3.48,0.579)(3.49,0.572)(3.50,0.568)(3.51,0.565)(3.52,0.563)(3.53,0.562)(3.54,0.561)(3.55,0.561)(3.56,0.561)(3.57,0.562)(3.58,0.563)(3.59,0.565)(3.60,0.565)(3.61,0.565)(3.62,0.563)(3.63,0.560)(3.64,0.555)(3.65,0.550)(3.66,0.544)(3.67,0.538)(3.68,0.533)(3.69,0.529)(3.70,0.527)(3.71,0.527)(3.72,0.530)(3.73,0.534)(3.74,0.542)(3.75,0.551)(3.76,0.564)(3.77,0.579)(3.78,0.596)(3.79,0.615)(3.80,0.635)(3.81,0.657)(3.82,0.678)(3.83,0.699)(3.84,0.719)(3.85,0.738)(3.86,0.756)(3.87,0.774)(3.88,0.791)(3.89,0.808)(3.90,0.824)};
\draw[magenta,thick] plot coordinates {(0.10,1.037)(0.11,1.033)(0.12,1.033)(0.13,1.036)(0.14,1.045)(0.15,1.064)(0.16,1.089)(0.17,1.108)(0.18,1.113)(0.19,1.105)(0.20,1.089)(0.21,1.075)(0.22,1.065)(0.23,1.062)(0.24,1.065)(0.25,1.074)(0.26,1.085)(0.27,1.097)(0.28,1.112)(0.29,1.130)(0.30,1.151)(0.31,1.172)(0.32,1.186)(0.33,1.184)(0.34,1.158)(0.35,1.109)(0.36,1.046)(0.37,0.974)(0.38,0.902)(0.39,0.836)(0.40,0.782)(0.41,0.745)(0.42,0.726)(0.43,0.726)(0.44,0.742)(0.45,0.767)(0.46,0.792)(0.47,0.806)(0.48,0.804)(0.49,0.787)(0.50,0.757)(0.51,0.723)(0.52,0.692)(0.53,0.669)(0.54,0.656)(0.55,0.653)(0.56,0.659)(0.57,0.673)(0.58,0.695)(0.59,0.725)(0.60,0.767)(0.61,0.827)(0.62,0.908)(0.63,1.014)(0.64,1.143)(0.65,1.286)(0.66,1.423)(0.67,1.527)(0.68,1.580)(0.69,1.581)(0.70,1.552)(0.71,1.516)(0.72,1.487)(0.73,1.463)(0.74,1.432)(0.75,1.385)(0.76,1.329)(0.77,1.277)(0.78,1.241)(0.79,1.215)(0.80,1.186)(0.81,1.138)(0.82,1.069)(0.83,0.991)(0.84,0.917)(0.85,0.852)(0.86,0.801)(0.87,0.762)(0.88,0.734)(0.89,0.714)(0.90,0.700)(0.91,0.696)(0.92,0.702)(0.93,0.721)(0.94,0.750)(0.95,0.787)(0.96,0.830)(0.97,0.878)(0.98,0.922)(0.99,0.951)(1.00,0.953)(1.01,0.924)(1.02,0.868)(1.03,0.798)(1.04,0.727)(1.05,0.665)(1.06,0.615)(1.07,0.579)(1.08,0.555)(1.09,0.540)(1.10,0.532)(1.11,0.529)(1.12,0.527)(1.13,0.527)(1.14,0.527)(1.15,0.528)(1.16,0.531)(1.17,0.540)(1.18,0.559)(1.19,0.589)(1.20,0.632)(1.21,0.688)(1.22,0.754)(1.23,0.823)(1.24,0.886)(1.25,0.933)(1.26,0.962)(1.27,0.978)(1.28,0.985)(1.29,0.985)(1.30,0.976)(1.31,0.961)(1.32,0.949)(1.33,0.949)(1.34,0.966)(1.35,0.997)(1.36,1.035)(1.37,1.077)(1.38,1.118)(1.39,1.154)(1.40,1.179)(1.41,1.190)(1.42,1.187)(1.43,1.172)(1.44,1.150)(1.45,1.132)(1.46,1.130)(1.47,1.158)(1.48,1.219)(1.49,1.315)(1.50,1.435)(1.51,1.561)(1.52,1.664)(1.53,1.729)(1.54,1.764)(1.55,1.798)(1.56,1.857)(1.57,1.950)(1.58,2.065)(1.59,2.176)(1.60,2.264)(1.61,2.322)(1.62,2.346)(1.63,2.320)(1.64,2.229)(1.65,2.079)(1.66,1.896)(1.67,1.707)(1.68,1.531)(1.69,1.381)(1.70,1.262)(1.71,1.177)(1.72,1.122)(1.73,1.090)(1.74,1.075)(1.75,1.070)(1.76,1.067)(1.77,1.063)(1.78,1.058)(1.79,1.057)(1.80,1.056)(1.81,1.051)(1.82,1.034)(1.83,1.006)(1.84,0.971)(1.85,0.937)(1.86,0.908)(1.87,0.887)(1.88,0.874)(1.89,0.872)(1.90,0.878)(1.91,0.891)(1.92,0.915)(1.93,0.951)(1.94,0.997)(1.95,1.046)(1.96,1.081)(1.97,1.089)(1.98,1.064)(1.99,1.010)(2.00,0.942)(2.01,0.875)(2.02,0.819)(2.03,0.779)(2.04,0.756)(2.05,0.746)(2.06,0.744)(2.07,0.746)(2.08,0.752)(2.09,0.764)(2.10,0.785)(2.11,0.817)(2.12,0.857)(2.13,0.902)(2.14,0.947)(2.15,0.989)(2.16,1.022)(2.17,1.043)(2.18,1.052)(2.19,1.053)(2.20,1.050)(2.21,1.048)(2.22,1.047)(2.23,1.049)(2.24,1.062)(2.25,1.090)(2.26,1.134)(2.27,1.185)(2.28,1.222)(2.29,1.229)(2.30,1.204)(2.31,1.159)(2.32,1.114)(2.33,1.077)(2.34,1.047)(2.35,1.023)(2.36,1.003)(2.37,0.987)(2.38,0.975)(2.39,0.967)(2.40,0.967)(2.41,0.977)(2.42,0.996)(2.43,1.024)(2.44,1.058)(2.45,1.098)(2.46,1.142)(2.47,1.192)(2.48,1.254)(2.49,1.328)(2.50,1.407)(2.51,1.475)(2.52,1.520)(2.53,1.547)(2.54,1.567)(2.55,1.587)(2.56,1.598)(2.57,1.586)(2.58,1.552)(2.59,1.511)(2.60,1.483)(2.61,1.478)(2.62,1.496)(2.63,1.528)(2.64,1.567)(2.65,1.607)(2.66,1.644)(2.67,1.675)(2.68,1.696)(2.69,1.708)(2.70,1.713)(2.71,1.716)(2.72,1.713)(2.73,1.693)(2.74,1.645)(2.75,1.571)(2.76,1.487)(2.77,1.409)(2.78,1.342)(2.79,1.285)(2.80,1.230)(2.81,1.178)(2.82,1.131)(2.83,1.092)(2.84,1.056)(2.85,1.016)(2.86,0.964)(2.87,0.901)(2.88,0.838)(2.89,0.783)(2.90,0.742)(2.91,0.719)(2.92,0.713)(2.93,0.721)(2.94,0.739)(2.95,0.758)(2.96,0.773)(2.97,0.785)(2.98,0.798)(2.99,0.819)(3.00,0.850)(3.01,0.887)(3.02,0.919)(3.03,0.934)(3.04,0.923)(3.05,0.890)(3.06,0.849)(3.07,0.810)(3.08,0.781)(3.09,0.764)(3.10,0.761)(3.11,0.771)(3.12,0.794)(3.13,0.827)(3.14,0.863)(3.15,0.887)(3.16,0.891)(3.17,0.876)(3.18,0.856)(3.19,0.841)(3.20,0.839)(3.21,0.848)(3.22,0.866)(3.23,0.896)(3.24,0.938)(3.25,0.993)(3.26,1.058)(3.27,1.130)(3.28,1.200)(3.29,1.254)(3.30,1.274)(3.31,1.252)(3.32,1.201)(3.33,1.136)(3.34,1.067)(3.35,0.993)(3.36,0.918)(3.37,0.845)(3.38,0.777)(3.39,0.712)(3.40,0.650)(3.41,0.594)(3.42,0.546)(3.43,0.509)(3.44,0.482)(3.45,0.462)(3.46,0.449)(3.47,0.443)(3.48,0.445)(3.49,0.453)(3.50,0.468)(3.51,0.486)(3.52,0.499)(3.53,0.504)(3.54,0.500)(3.55,0.494)(3.56,0.492)(3.57,0.500)(3.58,0.516)(3.59,0.539)(3.60,0.562)(3.61,0.579)(3.62,0.581)(3.63,0.570)(3.64,0.548)(3.65,0.522)(3.66,0.494)(3.67,0.466)(3.68,0.442)(3.69,0.424)(3.70,0.414)(3.71,0.411)(3.72,0.413)(3.73,0.418)(3.74,0.424)(3.75,0.433)(3.76,0.448)(3.77,0.472)(3.78,0.505)(3.79,0.549)(3.80,0.600)(3.81,0.655)(3.82,0.706)(3.83,0.744)(3.84,0.765)(3.85,0.775)(3.86,0.785)(3.87,0.802)(3.88,0.827)(3.89,0.859)(3.90,0.891)};
\foreach \x in {1,2,3} {\draw (\x,-.05)--(\x,.05); \node[below,scale=.7] at (\x,-.05) {$\x$};}
\foreach \y in {1,2} {\draw (-.02,\y)--(.02,\y); \node[left,scale=.7] at (-.02,\y) {$\y$};}
\end{tikzpicture}

{\small Figure 10. The s-wave strength, averaged with width 100 eV (magenta) and 200 eV (blue), divided by the average strength. The interval allowed by the signs, at $\Gamma=100$ eV, is in brown.}
\end{center}

There is indeed a bump, at about 1.6 keV, which is the highest one in the whole range, and which is inside the interval allowed by the signs. In order to see if it is significant, we use Theorem 8.3. The program {\tt bump.py} finds that the best bump between 300 and 3700 eV is at 1600 or 1620 eV, for all the widths $\Gamma=50$, 100, 200, 400 eV. At $\Gamma=100$ eV the likelihood ratio is 36, with $R=2.4$, between 1.1 and 4.5 at one standard deviation. At $\Gamma=200$ eV the ratio is 20, with $R=1.4$, between 0.7 and 2.6. On the other hand, at 1300 eV, for instance, there is no bump, with $R=0.0$, between $-0.4$ and 0.8, at $\Gamma=200$ eV.

For the levels we use simulations with random widths, at the same energies. A bump which is at least as good as the observed one appears somewhere in the whole range with probability 0.12, so by itself the bump is nothing special, and this is consistent with the fact that the widths of thorium pass the usual statistical tests \cite{dll}. But the signs say that we must look between 1040 and 1740 eV, and there the probability is 0.03. For the bigger interval 720--1820 eV, which covers all the widths up to 400 eV in Table 7, the probability is 0.04. In this computation the interval is fixed, while in reality it was found by using the same widths, via the numbers $f$ and the weights, so these probabilities must be taken with some care.

It is important to know where the bump comes from. There are 12 resonances between 1520 and 1720 eV, and 2 of them, at 1590.9 and 1632.4 eV, have 57\% of the strength. Without the one at 1632.4 eV, which is the strongest in the whole table, the likelihood ratio at 1620 eV would drop from 34 to 2.5, and the best bump would be elsewhere, at 2.6 keV. So everything here depends on 2 widths, and mostly on one of them.

Let us put now the signs and the widths together. As explained in section 8, these are different kinds of data, so the likelihood ratios $\Lambda,\Lambda'$ can be multiplied, and their logarithms can be added. In this way we obtain a likelihood for the position $E_d$ of the doorway, based on everything that we know. Here are the logarithms of the likelihood ratios, as functions of $E_d$, at $\Gamma=100$ eV:

\begin{center}
\begin{tikzpicture}[xscale=5,yscale=.25]
\draw[->] (.3,0)--(2.65,0) node[right] {$E_d$ (keV)};
\draw[->] (.3,0)--(.3,13.5) node[above] {$\log\Lambda$};
\draw[blue,very thick] plot coordinates {(0.30,2.833)(0.31,2.621)(0.32,2.565)(0.33,2.625)(0.34,2.755)(0.35,2.922)(0.36,3.099)(0.37,3.288)(0.38,3.474)(0.39,3.659)(0.40,3.855)(0.41,4.061)(0.42,4.270)(0.43,4.474)(0.44,4.676)(0.45,4.858)(0.46,5.013)(0.47,5.153)(0.48,5.289)(0.49,5.417)(0.50,5.538)(0.51,5.645)(0.52,5.736)(0.53,5.818)(0.54,5.884)(0.55,5.938)(0.56,5.981)(0.57,6.012)(0.58,6.027)(0.59,6.038)(0.60,6.028)(0.61,5.999)(0.62,5.951)(0.63,5.887)(0.64,5.815)(0.65,5.751)(0.66,5.697)(0.67,5.656)(0.68,5.638)(0.69,5.635)(0.70,5.635)(0.71,5.645)(0.72,5.645)(0.73,5.647)(0.74,5.653)(0.75,5.670)(0.76,5.697)(0.77,5.723)(0.78,5.742)(0.79,5.756)(0.80,5.779)(0.81,5.833)(0.82,5.920)(0.83,6.046)(0.84,6.198)(0.85,6.362)(0.86,6.523)(0.87,6.672)(0.88,6.805)(0.89,6.916)(0.90,7.016)(0.91,7.073)(0.92,7.087)(0.93,7.041)(0.94,6.943)(0.95,6.808)(0.96,6.650)(0.97,6.495)(0.98,6.371)(0.99,6.324)(1.00,6.398)(1.01,6.639)(1.02,7.068)(1.03,7.569)(1.04,7.849)(1.05,7.932)(1.06,7.951)(1.07,7.956)(1.08,7.957)(1.09,7.959)(1.10,7.965)(1.11,7.970)(1.12,7.972)(1.13,7.973)(1.14,7.980)(1.15,7.985)(1.16,7.987)(1.17,7.992)(1.18,7.999)(1.19,8.003)(1.20,8.010)(1.21,8.014)(1.22,8.018)(1.23,8.020)(1.24,8.023)(1.25,8.022)(1.26,8.021)(1.27,8.024)(1.28,8.025)(1.29,8.025)(1.30,8.024)(1.31,8.023)(1.32,8.026)(1.33,8.026)(1.34,8.027)(1.35,8.027)(1.36,8.026)(1.37,8.025)(1.38,8.026)(1.39,8.026)(1.40,8.022)(1.41,8.024)(1.42,8.025)(1.43,8.024)(1.44,8.024)(1.45,8.027)(1.46,8.028)(1.47,8.026)(1.48,8.024)(1.49,8.021)(1.50,8.018)(1.51,8.018)(1.52,8.016)(1.53,8.012)(1.54,8.013)(1.55,8.011)(1.56,8.013)(1.57,8.008)(1.58,8.009)(1.59,8.007)(1.60,8.007)(1.61,8.005)(1.62,8.005)(1.63,8.005)(1.64,8.004)(1.65,8.007)(1.66,8.007)(1.67,8.009)(1.68,8.014)(1.69,8.018)(1.70,8.019)(1.71,8.020)(1.72,8.024)(1.73,8.021)(1.74,8.014)(1.75,7.203)(1.76,4.482)(1.77,2.705)(1.78,1.709)(1.79,1.105)(1.80,0.598)(1.81,0.188)(1.82,0.003)(1.83,0.075)(1.84,0.270)(1.85,0.477)(1.86,0.653)(1.87,0.794)(1.88,0.903)(1.89,0.988)(1.90,1.055)(1.91,1.102)(1.92,1.127)(1.93,1.129)(1.94,1.113)(1.95,1.087)(1.96,1.058)(1.97,1.032)(1.98,1.008)(1.99,0.987)(2.00,0.966)(2.01,0.946)(2.02,0.925)(2.03,0.903)(2.04,0.881)(2.05,0.859)(2.06,0.837)(2.07,0.816)(2.08,0.795)(2.09,0.774)(2.10,0.754)(2.11,0.733)(2.12,0.712)(2.13,0.692)(2.14,0.673)(2.15,0.656)(2.16,0.640)(2.17,0.624)(2.18,0.611)(2.19,0.598)(2.20,0.585)(2.21,0.571)(2.22,0.559)(2.23,0.546)(2.24,0.533)(2.25,0.519)(2.26,0.506)(2.27,0.494)(2.28,0.483)(2.29,0.474)(2.30,0.466)(2.31,0.458)(2.32,0.451)(2.33,0.443)(2.34,0.435)(2.35,0.427)(2.36,0.418)(2.37,0.409)(2.38,0.401)(2.39,0.392)(2.40,0.383)(2.41,0.374)(2.42,0.365)(2.43,0.355)(2.44,0.346)(2.45,0.337)(2.46,0.329)(2.47,0.321)(2.48,0.312)(2.49,0.304)(2.50,0.297)(2.51,0.291)(2.52,0.286)(2.53,0.280)(2.54,0.275)(2.55,0.270)(2.56,0.265)(2.57,0.261)(2.58,0.257)(2.59,0.253)};
\draw[brown,very thick] plot coordinates {(0.30,0.031)(0.31,0.040)(0.32,0.046)(0.33,0.045)(0.34,0.033)(0.35,0.014)(0.36,-0.000)(0.37,-0.000)(0.38,-0.000)(0.39,-0.000)(0.40,-0.000)(0.41,-0.000)(0.42,-0.000)(0.43,-0.000)(0.44,-0.000)(0.45,-0.000)(0.46,-0.000)(0.47,-0.000)(0.48,-0.000)(0.49,-0.000)(0.50,-0.000)(0.51,-0.000)(0.52,-0.000)(0.53,-0.000)(0.54,-0.000)(0.55,-0.000)(0.56,-0.000)(0.57,-0.000)(0.58,-0.000)(0.59,-0.000)(0.60,-0.000)(0.61,-0.000)(0.62,-0.000)(0.63,0.008)(0.64,0.083)(0.65,0.189)(0.66,0.288)(0.67,0.359)(0.68,0.395)(0.69,0.404)(0.70,0.404)(0.71,0.417)(0.72,0.452)(0.73,0.500)(0.74,0.544)(0.75,0.567)(0.76,0.557)(0.77,0.516)(0.78,0.449)(0.79,0.363)(0.80,0.265)(0.81,0.159)(0.82,0.061)(0.83,0.004)(0.84,-0.000)(0.85,-0.000)(0.86,-0.000)(0.87,-0.000)(0.88,-0.000)(0.89,-0.000)(0.90,-0.000)(0.91,-0.000)(0.92,-0.000)(0.93,-0.000)(0.94,-0.000)(0.95,-0.000)(0.96,-0.000)(0.97,-0.000)(0.98,-0.000)(0.99,-0.000)(1.00,0.001)(1.01,-0.000)(1.02,-0.000)(1.03,-0.000)(1.04,-0.000)(1.05,-0.000)(1.06,-0.000)(1.07,-0.000)(1.08,-0.000)(1.09,-0.000)(1.10,-0.000)(1.11,-0.000)(1.12,-0.000)(1.13,-0.000)(1.14,-0.000)(1.15,-0.000)(1.16,-0.000)(1.17,-0.000)(1.18,-0.000)(1.19,-0.000)(1.20,-0.000)(1.21,-0.000)(1.22,-0.000)(1.23,-0.000)(1.24,-0.000)(1.25,-0.000)(1.26,-0.000)(1.27,-0.000)(1.28,0.001)(1.29,0.003)(1.30,0.004)(1.31,0.002)(1.32,0.001)(1.33,-0.000)(1.34,0.001)(1.35,0.005)(1.36,0.019)(1.37,0.047)(1.38,0.086)(1.39,0.127)(1.40,0.157)(1.41,0.168)(1.42,0.161)(1.43,0.145)(1.44,0.138)(1.45,0.162)(1.46,0.247)(1.47,0.406)(1.48,0.630)(1.49,0.896)(1.50,1.184)(1.51,1.486)(1.52,1.796)(1.53,2.110)(1.54,2.417)(1.55,2.704)(1.56,2.960)(1.57,3.179)(1.58,3.359)(1.59,3.498)(1.60,3.585)(1.61,3.606)(1.62,3.538)(1.63,3.374)(1.64,3.112)(1.65,2.766)(1.66,2.356)(1.67,1.909)(1.68,1.456)(1.69,1.025)(1.70,0.646)(1.71,0.348)(1.72,0.151)(1.73,0.061)(1.74,0.040)(1.75,0.046)(1.76,0.062)(1.77,0.080)(1.78,0.092)(1.79,0.092)(1.80,0.081)(1.81,0.064)(1.82,0.044)(1.83,0.025)(1.84,0.008)(1.85,-0.000)(1.86,-0.000)(1.87,-0.000)(1.88,-0.000)(1.89,-0.000)(1.90,-0.000)(1.91,-0.000)(1.92,0.001)(1.93,0.013)(1.94,0.033)(1.95,0.054)(1.96,0.062)(1.97,0.050)(1.98,0.022)(1.99,-0.000)(2.00,-0.000)(2.01,-0.000)(2.02,-0.000)(2.03,-0.000)(2.04,-0.000)(2.05,-0.000)(2.06,-0.000)(2.07,-0.000)(2.08,-0.000)(2.09,-0.000)(2.10,-0.000)(2.11,-0.000)(2.12,-0.000)(2.13,-0.000)(2.14,-0.000)(2.15,0.001)(2.16,0.007)(2.17,0.012)(2.18,0.012)(2.19,0.010)(2.20,0.007)(2.21,0.005)(2.22,0.006)(2.23,0.012)(2.24,0.030)(2.25,0.067)(2.26,0.119)(2.27,0.175)(2.28,0.221)(2.29,0.246)(2.30,0.243)(2.31,0.213)(2.32,0.168)(2.33,0.121)(2.34,0.083)(2.35,0.054)(2.36,0.035)(2.37,0.023)(2.38,0.014)(2.39,0.008)(2.40,0.006)(2.41,0.006)(2.42,0.010)(2.43,0.018)(2.44,0.035)(2.45,0.064)(2.46,0.117)(2.47,0.206)(2.48,0.340)(2.49,0.507)(2.50,0.690)(2.51,0.867)(2.52,1.026)(2.53,1.158)(2.54,1.259)(2.55,1.331)(2.56,1.385)(2.57,1.428)(2.58,1.466)(2.59,1.494)};
\draw[magenta,very thick] plot coordinates {(0.30,2.864)(0.31,2.661)(0.32,2.611)(0.33,2.670)(0.34,2.788)(0.35,2.936)(0.36,3.099)(0.37,3.288)(0.38,3.474)(0.39,3.659)(0.40,3.855)(0.41,4.061)(0.42,4.270)(0.43,4.474)(0.44,4.676)(0.45,4.858)(0.46,5.013)(0.47,5.153)(0.48,5.289)(0.49,5.417)(0.50,5.538)(0.51,5.645)(0.52,5.736)(0.53,5.818)(0.54,5.884)(0.55,5.938)(0.56,5.981)(0.57,6.012)(0.58,6.027)(0.59,6.038)(0.60,6.028)(0.61,5.999)(0.62,5.951)(0.63,5.895)(0.64,5.898)(0.65,5.940)(0.66,5.984)(0.67,6.015)(0.68,6.034)(0.69,6.039)(0.70,6.039)(0.71,6.062)(0.72,6.097)(0.73,6.147)(0.74,6.197)(0.75,6.237)(0.76,6.254)(0.77,6.239)(0.78,6.190)(0.79,6.119)(0.80,6.044)(0.81,5.992)(0.82,5.981)(0.83,6.050)(0.84,6.198)(0.85,6.362)(0.86,6.523)(0.87,6.672)(0.88,6.805)(0.89,6.916)(0.90,7.016)(0.91,7.073)(0.92,7.087)(0.93,7.041)(0.94,6.943)(0.95,6.808)(0.96,6.650)(0.97,6.495)(0.98,6.371)(0.99,6.324)(1.00,6.399)(1.01,6.639)(1.02,7.068)(1.03,7.569)(1.04,7.849)(1.05,7.932)(1.06,7.951)(1.07,7.956)(1.08,7.957)(1.09,7.959)(1.10,7.965)(1.11,7.970)(1.12,7.972)(1.13,7.973)(1.14,7.980)(1.15,7.985)(1.16,7.987)(1.17,7.992)(1.18,7.999)(1.19,8.003)(1.20,8.010)(1.21,8.014)(1.22,8.018)(1.23,8.020)(1.24,8.023)(1.25,8.022)(1.26,8.021)(1.27,8.024)(1.28,8.026)(1.29,8.028)(1.30,8.028)(1.31,8.025)(1.32,8.027)(1.33,8.026)(1.34,8.028)(1.35,8.032)(1.36,8.044)(1.37,8.072)(1.38,8.112)(1.39,8.153)(1.40,8.179)(1.41,8.192)(1.42,8.185)(1.43,8.169)(1.44,8.162)(1.45,8.189)(1.46,8.274)(1.47,8.433)(1.48,8.654)(1.49,8.917)(1.50,9.202)(1.51,9.504)(1.52,9.812)(1.53,10.122)(1.54,10.430)(1.55,10.715)(1.56,10.972)(1.57,11.187)(1.58,11.368)(1.59,11.504)(1.60,11.592)(1.61,11.611)(1.62,11.543)(1.63,11.380)(1.64,11.116)(1.65,10.773)(1.66,10.363)(1.67,9.919)(1.68,9.471)(1.69,9.043)(1.70,8.666)(1.71,8.367)(1.72,8.175)(1.73,8.082)(1.74,8.054)(1.75,7.249)(1.76,4.544)(1.77,2.785)(1.78,1.801)(1.79,1.196)(1.80,0.679)(1.81,0.252)(1.82,0.048)(1.83,0.100)(1.84,0.278)(1.85,0.477)(1.86,0.653)(1.87,0.794)(1.88,0.903)(1.89,0.988)(1.90,1.055)(1.91,1.102)(1.92,1.129)(1.93,1.142)(1.94,1.147)(1.95,1.141)(1.96,1.120)(1.97,1.082)(1.98,1.030)(1.99,0.987)(2.00,0.966)(2.01,0.946)(2.02,0.925)(2.03,0.903)(2.04,0.881)(2.05,0.859)(2.06,0.837)(2.07,0.816)(2.08,0.795)(2.09,0.774)(2.10,0.754)(2.11,0.733)(2.12,0.712)(2.13,0.692)(2.14,0.673)(2.15,0.657)(2.16,0.647)(2.17,0.636)(2.18,0.623)(2.19,0.608)(2.20,0.592)(2.21,0.576)(2.22,0.565)(2.23,0.558)(2.24,0.563)(2.25,0.586)(2.26,0.625)(2.27,0.669)(2.28,0.704)(2.29,0.720)(2.30,0.708)(2.31,0.672)(2.32,0.619)(2.33,0.565)(2.34,0.518)(2.35,0.481)(2.36,0.453)(2.37,0.432)(2.38,0.414)(2.39,0.401)(2.40,0.389)(2.41,0.380)(2.42,0.374)(2.43,0.373)(2.44,0.381)(2.45,0.402)(2.46,0.446)(2.47,0.527)(2.48,0.652)(2.49,0.811)(2.50,0.987)(2.51,1.158)(2.52,1.312)(2.53,1.438)(2.54,1.534)(2.55,1.602)(2.56,1.650)(2.57,1.689)(2.58,1.723)(2.59,1.748)};
\foreach \x in {0.5,1,1.5,2,2.5} {\draw (\x,-.3)--(\x,.3); \node[below,scale=.7] at (\x,-.3) {$\x$};}
\foreach \y in {4,8,12} {\draw (.29,\y)--(.31,\y); \node[left,scale=.7] at (.29,\y) {$\y$};}
\end{tikzpicture}

{\small Figure 11. The logarithm of the likelihood ratio for a doorway at $E_d$, from the 16 signs (blue), from the s-wave widths (brown), and from both (magenta).}
\end{center}

The signs give a plateau, and the widths choose a point on it. The maximum is at 1608 eV for $\Gamma=100$ eV, and the energies whose likelihood is at most $\sqrt e$ times smaller are those from 1568 to 1638 eV. For $\Gamma=200$ eV we find 1598 eV, and from 1542 to 1652 eV.

There is a more direct way of asking if the signs and the widths point to the same place. We fix the widths, we give to each of the 65536 sign patterns the best sum of the 2 logarithms, over all $E_d$ and over the widths $\Gamma=50$, 100, 200, 400 eV, and we count the patterns which are at least as good as the observed one. There are 22 of them, so the level is 0.0003. With the first 10 signs fixed, there are 8 patterns out of 64. So the agreement is good, but the last 6 signs are not enough for making it significant by themselves.

\bigskip

{\bf The sizes.} We can now go back to the question of the weak matrix element, by using the results in section 4. We have $c=0.92$ and $M=1.13$ meV there, and the narrow crossing doorways in Table 7 give practically the same values. We use a width of 2 MeV for the single-particle states, and for the crossing doorway we use $E_d=1620$ eV and $\Gamma=100$ eV, with the numbers being taken at $E=0$. The situation is as follows, for various scenarios:

\begin{center}\small
\begin{tabular}{|c|c|c|c|}
\hline
Scenario&$W\sqrt{R\,\phi}$ (eV)&$\mu$ at 1 eV&$R\,\phi$ needed at 1 eV\\
\hline
distant states, on both sides&384&0.003&150000\\
crossing doorway, distant p-state&44&0.021&1900\\
crossing pair, both of 100 eV&10&0.091&100\\
crossing doorway, p-state of 3 keV&2.0&0.45&4.2\\
\hline
\end{tabular}

\smallskip
{\small Table 9. What the signs of thorium require, in various scenarios.}
\end{center}

The first line is the old problem. Even when choosing the best positions for the 2 distant states, the signs require a matrix element of several hundred eV, and this is not possible for such states \cite{dkt}. The second line is a doorway on the s-wave side only, with the p-wave resonances getting their strength from a distant state, as usual. This is better by a factor of 9, but still not good. The third line is a pair of narrow states, of opposite parity, in the spirit of \cite{abs}. Here the state $D'$ is narrow, and far away from the 10 effects below 250 eV, and it can bring a part $\phi$ of the p-wave strength there only if at 1620 eV it brings 1000 times more. But according to \cite{dll} the p-wave strength is about the same in all the intervals of 500 eV, up to 2 keV, when completing the missing resonances as usual. So this fails too.

Thus only the last type of scenario is left, with a narrow doorway on the s-wave side, and with a state of a few keV on the p-wave side, covering all the data, for which we have used $E_d'=1000$ eV and $\Gamma'=3000$ eV, and bringing most of the p-wave strength. With the measured bump, $R=2.4$, and with $\phi$ close to 1, the needed weak matrix element is
$$W=1.3\ {\rm eV}$$
at $\Gamma=100$ eV, and between 1.0 and 2.0 eV when taking into account the error on $R$. At $\Gamma=200$ eV we find 1.2 eV, between 0.9 and 1.7. So we are close to the usual size. The doorway then gives between 26\% and 35\% of the mean square of the weak matrix elements below 250 eV, at $\Gamma=100$ eV, and between 38\% and 60\%, at $\Gamma=200$ eV, depending on whether the value 1.13 meV is for the random part, or for the total. All this is just an order of magnitude, because $S'$ has an error of 36\%, and because of the assumptions on $D'$. Also, near $E_d$ the bump itself makes the regression of $\langle s,D\rangle$ on $g_s$ weaker, and a bump of width 100 eV, with $R=2.4$, corresponds in fact to a doorway term of width 184 eV.

\bigskip

{\bf The weak points.} In the above scenario the numbers agree with each other, but the doorway itself is unusual, for 2 reasons. Its width of about 100 eV is very small, because an ordinary doorway has a width of tens of keV \cite{hkl}. A narrow state is natural if it lives in the second well of the nuclear potential, and such states were proposed for thorium in \cite{dno}. Also, the state $D'$ must bring most of the p-wave strength on a few keV, and we do not know of any independent evidence for this.

Regarding the sizes, with $W=1.3$ eV the doorway gives matrix elements of root mean square 24 meV at 1620 eV, 11 meV at 1516 eV, 4 meV at 1899 eV and 3 meV at 1967 eV, instead of 1 meV at low energy. The values corresponding to Table 5 are 2.7 meV at 1516 eV, 2.4 meV at 1899 eV, and 12 meV at 1967 eV. The first one is rather small, but this happens with probability 0.2 for a Gaussian variable, and 0.4 for a product of 2 such variables. The last one is too big, for all the models.

\bigskip

{\bf What to measure.} The simplest test concerns the sizes, because between 1.5 and 1.7 keV the effects should be much bigger than elsewhere, with matrix elements of about 20 meV. A mere change of sign does not predict this, so a few measurements there could help. As for the signs, the doorway prefers the plus sign below 1.6 keV, and the minus sign above, far from the s-wave resonances. In particular, the signs between 300 and 1500 eV should be mostly plus in the middle of the gaps. Finally, it would be useful to measure again the effect at 1967 eV, and the widths of the 2 resonances at 1590.9 and 1632.4 eV.

As a conclusion, in thorium-232 a preferred sign which changes with the energy explains the data much better than a constant one. A narrow doorway crossing the data does this, and it should come with a bump in the s-wave strength, in a known interval. There is such a bump, at 1.6 keV, with about the right size, but it depends on very few resonances. So this is just a candidate, and we do not know what the narrow state could be. We hope that the above computations can help in choosing the next measurements.

\end{document}